\documentclass[11pt,table]{amsart}

\usepackage[margin=1.1in]{geometry}
\usepackage{amscd,amsmath,amsxtra,amsthm,amssymb,xr,mathrsfs,mathtools,enumerate,comment,orcidlink}
\usepackage{enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usetikzlibrary{calc}
\usepackage{tikz-3dplot}
\IfFileExists{stmaryrd.sty}{\usepackage{stmaryrd}}{}
\IfFileExists{commath.sty}{\usepackage{commath}}{}
\usepackage{multirow}
\usepackage{xcolor}
\usepackage{svg}
\usepackage{graphics}
\usepackage{longtable}
\usepackage{pdflscape}
\usepackage{booktabs}
\usepackage{hyperref}

\definecolor{vegasgold}{rgb}{0.77, 0.7, 0.35}
\definecolor{darkgoldenrod}{rgb}{0.72, 0.53, 0.04}
\definecolor{gold(metallic)}{rgb}{0.83, 0.69, 0.22}

\hypersetup{
 colorlinks=true,
 linkcolor=darkgoldenrod,
 filecolor=brown,
 urlcolor=gold(metallic),
 citecolor=darkgoldenrod,
}

\newtheorem{lthm}{Theorem}

\usepackage[all,cmtip]{xy}

\DeclareFontFamily{U}{wncy}{}
\DeclareFontShape{U}{wncy}{m}{n}{<->wncyr10}{}
\DeclareSymbolFont{mcy}{U}{wncy}{m}{n}
\DeclareMathSymbol{\Sh}{\mathord}{mcy}{"58}

\IfFileExists{t2aenc.def}{\usepackage[T2A,T1]{fontenc}}{%
  \usepackage[T1]{fontenc}\usepackage{lmodern}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem*{theorem*}{Theorem}
\newtheorem*{ass*}{Assumption}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{example}[theorem]{Example}

\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\op}[1]{\operatorname{#1}}

\newcommand{\Gal}{\op{Gal}}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\F}{\mathbb{F}}

\newcommand{\Hom}{\mathrm{Hom}}

\newcommand{\len}{\mathrm{len}}

\DeclareMathSymbol{\sha}{\mathord}{mcy}{"58}

\makeatletter
\newcommand{\mylabel}[2]{#2\def\@currentlabel{#2}\label{#1}}
\makeatother

\numberwithin{equation}{section}

\newcommand{\Nm}{\operatorname{N}}
\newcommand{\Aut}{\operatorname{Aut}}

\newcommand{\Frob}{\operatorname{Frob}}

\newcommand{\ol}{\overline}

\newcommand{\End}{\operatorname{End}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\GL}{\operatorname{GL}}

\allowdisplaybreaks[2]

\title[Ordinary isogeny volcanoes of Drinfeld modules]{Ordinary isogeny volcanoes of Drinfeld modules\\and the inverse problem}
\author[Anwesh Ray]{Anwesh Ray\,\orcidlink{0000-0001-6946-1559}}
\hypersetup{pdfauthor={Anwesh Ray}}

\begin{document}
\begin{abstract}
Let $L$ be a prime of $A:=\F_q[T]$. We describe the
connected components of ordinary $L$-isogeny graphs of
Drinfeld modules of arbitrary rank over finite fields,
with and without level structure. 
We give a lattice-theoretic characterization of the vertices
lying on the crater and explicit formulae for the depth of
each vertex and the height of each connected component. We also describe an algorithm to
decide whether a given finite directed multigraph occurs
as such a component. Every graph which occurs is realized
over $A/P$ for infinitely many primes $P$. In the rank $2$ case, we
show that every abstract $L$-volcano arises as an isogeny graph, subject to two explicit exceptions.
\end{abstract}
\maketitle

\section{Introduction}

Let $\mathcal E$ be an ordinary elliptic curve defined over a finite
field $k$ of characteristic $p>3$ and let $\ell\ne p$ be a prime
number. Associated to $\mathcal E$ is an imaginary quadratic field
$K:=\Q(\pi_{\mathcal E})$, where $\pi_{\mathcal E}$ denotes the
Frobenius endomorphism of $\mathcal E$. Denote by $\mathcal O_K$
the ring of integers of $K$. We have inclusions
\[
 \Z[\pi_{\mathcal E}]\subseteq\End_k(\mathcal E)
 \subseteq\mathcal O_K.
\]
As $\mathcal E'$ varies over the elliptic curves which are
$k$-isogenous to $\mathcal E$, the rings $\End_k(\mathcal E')$
run through all the orders in $K$ containing $\Z[\pi_{\mathcal E}]$
(cf.~\cite[Theorem~4.2]{Waterhouse}).

Consider the $\ell$-isogeny graph whose vertices are the
$j$-invariants of ordinary elliptic curves over $k$. The edges
from $j$ correspond to the roots in $k$ of the modular polynomial
$\Phi_\ell(X,j)$, counted with multiplicity. Let $X$ denote the
connected component of $j(\mathcal E)$ and assume that
$0,1728\notin X$. For each vertex of $X$ choose a representative
$\mathcal E'$ in the $k$-isogeny class of $\mathcal E$.

It follows from the work of Kohel \cite[Chapter~4]{Kohel} that
$X$ is an \emph{$\ell$-volcano}. The terminology is due to
Fouquet \cite{Fouquet} (see also \cite{FM}). The \emph{height}
$h$ of $X$ and the \emph{depth} $d(\mathcal E')$ of
$j(\mathcal E')$ are given by
\[
 \begin{aligned}
 h&:=v_\ell([\mathcal O_K:\Z[\pi_{\mathcal E}]])\\
 d(\mathcal E')&:=v_\ell([\mathcal O_K:\End_k(\mathcal E')]).
 \end{aligned}
\]
We briefly recall the structure of an $\ell$-volcano
(cf.~\cite[Definition~1 and Theorem~7]{Sutherland}).
The vertices of $X$ are partitioned into $h+1$ levels
$V_0,\ldots,V_h$, where $V_i$ consists of the vertices of
depth $i$. The subgraphs induced by $V_0$ and $V_h$ are
called the \emph{crater} and the \emph{floor}, respectively.
Thus the crater consists precisely of those vertices whose
endomorphism rings are maximal at $\ell$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  crater/.style={
    circle, fill=blue!40!black,
    inner sep=0pt, minimum size=10pt
  },
  middle/.style={
    circle, fill=teal!80!black,
    inner sep=0pt, minimum size=8pt
  },
  floorvertex/.style={
    circle, draw=blue!40!black, fill=white,
    line width=.9pt, inner sep=0pt, minimum size=7pt
  },
  branch/.style={draw=black!75, line width=.8pt},
  horizontal/.style={draw=blue!40!black, line width=1.1pt}
]

\node[anchor=east] at (-5,0)
  {$V_0$ \quad \textbf{Crater}};
\node[anchor=east] at (-5,-1.6)
  {$V_1$ \quad \textbf{Depth $1$}};
\node[anchor=east] at (-5,-3.2)
  {$V_2$ \quad \textbf{Floor}};

\foreach \i in {0,...,4}{
  \node[crater] (v\i) at ({1.4*(\i-2)},0) {};
}

\draw[horizontal] (v0) -- (v1) -- (v2) -- (v3) -- (v4);
\draw[horizontal] (v0)
  .. controls (-2,1.4) and (2,1.4) .. (v4);

\node[font=\small] at (0,0.5) {Maximal at $2$};

\foreach \i in {0,...,4}{
  \node[middle] (w\i) at ({1.95*(\i-2)},-1.6) {};
  \draw[branch] (v\i) -- (w\i);

  \foreach \j in {0,1}{
    \node[floorvertex] (u\i\j)
      at ({1.95*(\i-2)+0.96*(\j-0.5)},-3.2) {};
    \draw[branch] (w\i) -- (u\i\j);
  }
}

\end{tikzpicture}
\caption{A $2$-isogeny volcano of height $2$ with five
vertices on the crater. Each edge represents an isogeny
and its dual.}
\label{fig:elliptic-volcano}
\end{figure}

The crater is connected and its edges are called
\emph{horizontal}. The number $b$ of horizontal edges from
each vertex on the crater is $0$, $1$ or $2$ according as
$\ell$ is inert, ramified or split in $K$. In the inert case
the crater consists of a single vertex. Otherwise, its
cardinality is the order of $[\mathfrak l]$ in
$\Pic(\mathcal O_0)$, where $\mathcal O_0$ is the endomorphism
ring at the crater and $\mathfrak l$ is a prime of
$\mathcal O_0$ of norm $\ell$.

Deleting the horizontal edges and identifying each remaining
isogeny with its dual gives a disjoint union of isomorphic
trees of height $h$, one rooted at each vertex of the crater.
If $h>0$, each root has $\ell+1-b$ children and each vertex
of depth $0<i<h$ has $\ell$ children. Every vertex of positive
depth has a unique parent. In particular, $d(\mathcal E')$
is the distance from $j(\mathcal E')$ to the crater.

Given an abstract $\ell$-volcano, one may ask if it occurs as a
connected component of the ordinary $\ell$-isogeny graph over
$\F_p$ for some prime $p$. This is the \emph{inverse volcano
problem} studied by Bambury, Campagna and Pazuki \cite{BCP}.
For a prescribed $\ell$-volcano of positive height they show that
there are infinitely many such primes $p$. For a volcano of height zero
they obtain infinitely many pairs $(p,\ell)$. On the other hand,
they give an example of a $2$-volcano of height one which does
not occur over $\F_{p^2}$ for any odd prime $p$
(cf.~\cite[Section~5]{BCP}). Ghitza, Gupta and Kortge \cite{GGK}
study the problem over $\F_{p^a}$ for fixed $a>1$ and give a
criterion in terms of ideal class groups of imaginary quadratic
orders.

Let $N\geq 1$ be an integer coprime to $p\ell$. Recall that
the group of $N$-torsion points of $\mathcal E$ over $\ol k$
is isomorphic to $(\Z/N\Z)^2$. A level structure on $\mathcal E$
amounts to specifying additional data on $\mathcal E[N]$.
We consider the following three types of level structures
(cf.~\cite[Chapter~3]{KM} and \cite[Section~1.5]{DS}).
\begin{enumerate}
 \item A $\Gamma_0(N)$-structure is a cyclic subgroup
 $C\subseteq\mathcal E[N]$ of order $N$.
 \item A $\Gamma_1(N)$-structure is a point
 $P\in\mathcal E[N]$ of exact order $N$.
 \item A $\Gamma(N)$-structure, also referred to as a
 \emph{full level structure}, is an ordered basis $(P,Q)$
 of $\mathcal E[N]$ over $\Z/N\Z$.
\end{enumerate}
Note that a full level structure $(P,Q)$ determines a
$\Gamma_1(N)$-structure $P$, which in turn determines a
$\Gamma_0(N)$-structure $\langle P\rangle$.

Since $\ell\nmid N$, an $\ell$-isogeny
$f\colon\mathcal E\to\mathcal E'$ induces an isomorphism
\[
 f\colon\mathcal E[N]\xrightarrow{\sim}\mathcal E'[N].
\]
Thus a level structure $s$ on $\mathcal E$ induces a level
structure $f(s)$ on $\mathcal E'$. One may therefore consider
the $\ell$-isogeny graph whose vertices are isomorphism
classes of pairs $(\mathcal E,s)$. Such graphs have been
studied by Lei and M\"uller \cite{LM} and Perrin and Voloch
\cite{PV}.

In this article we study ordinary isogeny graphs of Drinfeld
modules of arbitrary rank, with and without level structure.
We determine their connected components and give a finite
criterion for a directed multigraph to occur as such a component.

Drinfeld \cite{Drinfeld} introduced elliptic modules as function
field analogues of elliptic curves. Let $q$ be a prime power and set
$A:=\F_q[T]$ and $F:=\F_q(T)$. By a prime of $A$ we mean a monic
irreducible polynomial. Let $k=\F_{q^n}$ be equipped with an
$\F_q$-algebra homomorphism $\gamma\colon A\to k$ with kernel
$(P)$. Set $\theta:=\gamma(T)$ and let $\tau$ denote the map
$x\mapsto x^q$. A Drinfeld module $\phi$ of rank $r\geq2$ over
$k$ is determined by the action of $T$ on the additive group
of $\ol k$ given by
\[
 \phi_T=\theta+g_1\tau+\cdots+g_r\tau^r
\]
where $g_i\in k$ and $g_r\ne0$. For $a\in A$ denote by
$\phi[a]$ the kernel of $\phi_a$ on $\ol k$. We say that
$\phi$ is \emph{ordinary} if $\dim_{A/P}\phi[P]=r-1$.

Fix a prime $L\ne P$ and set $Q:=q^{\deg L}$. The $L$-torsion
$\phi[L]$ is a vector space of dimension $r$ over $A/L$.
Let $\pi:=\tau^n$ denote the Frobenius endomorphism of $\phi$.
A cyclic $L$-isogeny defined over $k$ is determined, up to
isomorphism of the target, by a line $D\subseteq\phi[L]$ which
is stable under $\pi$. In particular, the points of $D$ need
not all be defined over $k$. The vertices of our graph are the
$k$-isomorphism classes of ordinary Drinfeld modules of rank $r$.
For each such $D$ there is an edge
\[
 [\phi]\longrightarrow[\phi/D].
\]
Distinct lines give distinct edges even when the targets are
isomorphic over $k$. For $N$ coprime to $PL$ we consider also the
graph whose vertices are the classes of pairs $(\phi,s)$, where
$s$ is a cyclic submodule of $\phi[N]$ isomorphic to $A/N$, a
point of exact order $N$ or an ordered basis of $\phi[N]$ over
$A/N$. These are the $\Gamma_0(N)$, $\Gamma_1(N)$ and $\Gamma(N)$
structures, respectively. The marking $s$ is defined over $\ol k$
and is carried to its image under the isogeny.

Caranay \cite{Caranay} and Caranay, Greenberg and Scheidler
\cite[Section~3]{CGS} studied the rank two graph of $j$-invariants
over $A/P$. For $\phi$ ordinary of rank two, $E:=F(\pi)$ is
quadratic over $F$. Denote by $\mathcal O$ the integral closure
of $A$ in $E$ and write
\[
 \begin{aligned}
 A[\pi]&=A+f_\pi\mathcal O\\
 \End_k(\phi)&=A+f_\phi\mathcal O.
 \end{aligned}
\]
As in the case of elliptic curves, the depth of $[\phi]$ is
$v_L(f_\phi)$ and the height of its component is $v_L(f_\pi)$.

There are two difficulties in extending this description to
higher rank. First, let $f\colon\phi\to\psi$ be a cyclic
$L$-isogeny and let $f^\vee$ satisfy $f^\vee f=\phi_L$. Then
\[
 \ker(f^\vee)\simeq\phi[L]/\ker(f)\simeq(A/L)^{r-1}.
\]
Thus for $r>2$ the dual isogeny does not give an edge in the
opposite direction. Secondly, let $A_L$ denote the completion of $A$
at $L$ and $F_L$ its fraction field. The orders between $A_L[\pi]$
and $\mathcal O\otimes_A A_L$ need no longer be linearly ordered
by inclusion. It is therefore natural to ask how to define the
crater and the depth of a vertex, and whether every vertex
can be joined to the crater by a directed path.

For Drinfeld modules with complex multiplication in generic
characteristic, Chen \cite[Theorem~5.17 and Remark~5.18]{Chen}
studies isogeny graphs under suitable hypotheses
on the endomorphism order and the period lattice. In our setting
one must further determine which of the kernels are defined over
the ground field. Related questions for abelian varieties have
been studied by Brooks, Jetchev and Wesolowski \cite{BJW} in
the presence of locally maximal real multiplication and by
Arpin, Marseglia and Springer \cite{AMS} for commutative
endomorphism algebras with a fixed order which is Bass at the
prime in question. We impose no Bass hypothesis on $A_L[\pi]$.
For computations of isogenies of ordinary abelian varieties via
ideals, see Costa, Dupuy, Marseglia, Roe and Vincent \cite{CDMRV}.

Let $\mathcal C$ be an ordinary $k$-isogeny class of rank $r$
and let $\phi\in\mathcal C$. By Tate's isogeny theorem,
$\End_k(\phi)\otimes_A A_L$ is the centralizer of $\pi$ in
$\End_{A_L}(T_L(\phi))$, where $T_L(\phi)$ is the $L$-adic
Tate module of $\phi$ (cf.~Theorem~\ref{thm:Tate}).
By Theorem~\ref{thm:endalg} and
Corollary~\ref{cor:ordinaryendomorphism}, the endomorphism algebra
\[
 \End_k(\phi)\otimes_A F=F(\pi)=E
\]
is a separable extension of $F$ of degree $r$ with a unique place
above infinity. Set $R:=A[\pi]$ and denote by $\mathcal O$ the
integral closure of $A$ in $E$. By a result of Karemaker,
Katen and Papikian
\cite[Theorem~B]{KKP} (see also \cite{Correction}), the
$k$-isomorphism classes in $\mathcal C$ are parametrized by the
fractional $R$-ideals up to multiplication by elements of
$E^\times$. The ideals here need not be invertible.

We first explain how to describe the edges of the isogeny
graph in terms of fractional ideals. Fix $\phi_0\in\mathcal C$
such that $\End_k(\phi_0)=R$. Given $\phi\in\mathcal C$,
let $\mathfrak a$ be the fractional $R$-ideal associated to
$\phi$ under the above correspondence. We shall work with
the dual ideal
\[
 I:=(R:\mathfrak a)=\{x\in E\mid x\mathfrak a\subseteq R\}.
\]
The advantage of working with the dual ideal is that an
isogeny from $\phi$ to $\phi'$ corresponds to an inclusion
of ideals $I\subseteq I'$ in the same direction. More
precisely, we show that the cyclic $L$-isogenies from $\phi$
correspond to fractional $R$-ideals $I'$ containing $I$
such that
\[
 I'/I\simeq A/L
\]
as $A$-modules (cf.~Lemma~\ref{lem:edges}). Furthermore,
there is an isomorphism of $A$-modules
\[
 \phi[N]\simeq I/NI
\]
under which the map on $N$-torsion induced by the isogeny
is given by the natural map $I/NI\to I'/NI'$
(cf.~Proposition~\ref{prop:ideals}).

Since $L$ annihilates $I'/I$, we have
$I\subseteq I'\subseteq L^{-1}I$. In particular,
\[
 J:=I[1/L]=I'[1/L].
\]
Since $N$ is coprime to $L$, the natural identifications
\[
 I/NI\simeq J/NJ\simeq I'/NI'
\]
allow us to view the level structure $s$ as a level
structure on $J/NJ$, which remains unchanged under the
isogeny. Set $I_L:=I\otimes_A A_L$. Since $I=J\cap I_L$
in $E\otimes_F F_L$, it suffices to determine how $I_L$
changes under a cyclic $L$-isogeny.

Let $\ol\chi_\phi(X)$ denote the reduction modulo $L$ of
the characteristic polynomial of Frobenius. Its distinct
irreducible factors correspond to the local factors of
$\mathcal B:=A_L[\pi]$. Since $I'/I$ is one-dimensional
over $A/L$, Frobenius acts on it by multiplication by
some $c\in A/L$. It follows that $\ol\chi_\phi(c)=0$
and that $I_L$ and $I'_L$ agree at every local factor
except the one corresponding to $X-c$. In particular,
if $\ol\chi_\phi(X)$ has no root in $A/L$, every vertex
in $\mathcal C$ is isolated.

Write
\[
 \begin{aligned}
 \mathcal B&=\mathcal B_+\times\mathcal B_-\\
 I_L&=M_+\times M_-.
 \end{aligned}
\]
Here $\mathcal B_+$ is the product of the local factors
corresponding to the linear factors of $\ol\chi_\phi(X)$
and $\mathcal B_-$ is the product of the remaining factors.
Thus a cyclic $L$-isogeny replaces $M_+$ by a lattice
$M'_+$ containing $M_+$ with index $Q$ and leaves
$M_-$ unchanged.

For instance, if $r=3$ and $\ol\chi_\phi(X)=(X-c)g(X)$
with $g(X)$ irreducible of degree two, then only the
lattice corresponding to $X-c$ can vary.

Set $E_+:=\mathcal B_+\otimes_{A_L}F_L$ and let
$\mathcal O_+$ denote the integral closure of
$\mathcal B_+$ in $E_+$. Since the triple $(J,M_-,s)$
remains fixed along an edge, we consider the subgroup
of $E^\times$ preserving this triple
\[
 \Delta_s:=\{a\in E^\times\mid aJ=J\text{ and }
 aM_-=M_-\text{ and }as=s\}.
\]
In the absence of a level structure we omit the condition
$as=s$.

Connectedness is understood with respect to the underlying
undirected graph. A directed graph is strongly connected
if any vertex can be reached from any other by a directed
path.

\begin{lthm}\label{main:A}
Let $X$ be the connected component of $[\phi,s]$ and
suppose that $X$ has an edge. Then the following assertions
hold.
\begin{enumerate}
 \item The graph $X$ is strongly connected. A vertex in
 $\mathcal C$ belongs to $X$ if and only if its associated
 triple is $(aJ,aM_-,as)$ for some $a\in E^\times$.

 \item The vertices of $X$ are parametrized by the full
 $\mathcal B_+$-lattices $M$ in $E_+$ up to multiplication
 by elements of $\Delta_s$. The edges from $[M]$ correspond
 to inclusions $M\subset M'$ of index $Q$.

 \item The crater consists of the vertices $[M]$ for which
 $\mathcal O_+M=M$. The depth of $[M]$ and the height of
 $X$ are given by
 \[
  \begin{aligned}
   d(M)&=\len_{A_L}(\mathcal O_+M/M)\\
   H&=\len_{A_L}(\mathcal O_+/\mathcal B_+).
  \end{aligned}
 \]
 Every integer between $0$ and $H$ occurs as a depth.
 Moreover, every shortest directed path from $[M]$ to
 the crater has length $d(M)$ and ends at
 $[\mathcal O_+M]$.
\end{enumerate}
\end{lthm}
The first two assertions follow from Theorem~\ref{thm:main}
and Proposition~\ref{prop:forward}. Theorem~\ref{main:A} follows from Theorems~\ref{thm:main}
and~\ref{thm:layers} and Proposition~\ref{prop:forward}.

We now consider the inverse volcano problem. Given a finite
directed multigraph $G$, we ask whether $G$ occurs as a
connected component of an ordinary $L$-isogeny graph of
Drinfeld modules of rank $r$.

\begin{lthm}\label{main:B}
Fix $q$, a prime $L$ of $A$ and an integer $r\geq2$.
In the marked case, fix in addition the type of level
structure and a level $N$ coprime to $L$.

For every integer $n\geq1$, there is an algorithm which
produces a finite list of directed multigraphs
$G_1,\ldots,G_t$ on $n$ vertices such that a directed
multigraph $G$ on $n$ vertices is isomorphic to a connected
component of an ordinary $L$-isogeny graph of Drinfeld
modules of rank $r$ over some finite $A$-field if and only
if $G\simeq G_i$ for some $1\leq i\leq t$.

Furthermore, each $G_i$ occurs as a connected component
over $A/P$ for infinitely many primes $P$.
\end{lthm}

We briefly describe the algorithm in Theorem~\ref{main:B}.
Let $n$ be the number of vertices of $G$. We may assume
that $G$ has at least one edge, since an isolated vertex
can always be realized.

\begin{enumerate}
 \item We first determine a finite list of possibilities
 for the group $\Delta_s$ in Theorem~\ref{main:A}. Since
 the crater has at most $n$ vertices, we show that
 $\Delta_s$ admits a set of at most $r+1$ generators,
 each of whose minimal polynomials over $F$ is of the form
 \[
  X^b+c_1X^{b-1}+\cdots+c_b
 \]
 where $b\leq r$, $c_i\in A$ and $\deg c_i\leq in\deg L$
 whenever $c_i\ne0$. Thus there are only finitely many
 possibilities for these generators.

 \item For each such group $\Delta_s$, set
 $K:=F(\Delta_s)$. We determine the possible lattices
 $J$ and $M_-$ up to a change of basis and consider
 all markings $s$ of the prescribed type on $J/NJ$.
 We retain those triples $(J,M_-,s)$ whose stabilizer
 in $K^\times$ is precisely $\Delta_s$.

 \item Since the height of the volcano is at most $n-1$,
 Theorem~\ref{main:A} gives
 \[
  \len_{A_L}(\mathcal O_+/\mathcal B_+)\leq n-1.
 \]
 In particular,
 \[
  L^{n-1}\mathcal O_+\subseteq\mathcal B_+
  \subseteq\mathcal O_+.
 \]
 We show that it suffices to determine the possible
 orders $\mathcal B_+$ and the corresponding lattices
 by working modulo $L^{n+1}\mathcal O_+$.

 \item For each of the above choices, we construct the
 graph described in Theorem~\ref{main:A}. Its vertices
 are represented by $\mathcal B_+$-lattices modulo
 multiplication by $\Delta_s$. To determine the edges
 from a vertex $[M]$, we list all $\mathcal B_+$-lattices
 $M'$ satisfying
 \[
  M\subseteq M'\subseteq L^{-1}M
  \quad\text{and}\quad [M':M]=Q.
 \]
 Each such lattice gives an edge from $[M]$ to $[M']$.

 \item We retain the graphs with $n$ vertices and compare
 their adjacency matrices with that of $G$, up to a
 simultaneous permutation of the rows and columns.
\end{enumerate}

The proof that the above procedure yields precisely the
ordinary $L$-isogeny components of rank $r$ is given in
Section~\ref{sec:recognition}. The assertion that each
such component occurs over $A/P$ for infinitely many
primes $P$ follows from Theorem~\ref{thm:inverse}.

In rank two we obtain an explicit solution to the inverse
volcano problem. An abstract rank two $L$-volcano has the
same structure as an isogeny volcano of elliptic curves,
with $\ell$ replaced by $Q=q^{\deg L}$. It is determined
by its height $h$, the number $m$ of vertices on the crater
and the number $b$ of horizontal edges from each crater
vertex. There are three possibilities.
\begin{enumerate}
 \item In the inert case $b=0$ and $m=1$.
 \item In the ramified case $b=1$ and $m=1$ or $2$.
 \item In the split case $b=2$ and $m$ is any positive
 integer.
\end{enumerate}
We refer to Definition~\ref{def:abstracttwo} for the
precise definition.

\begin{lthm}\label{main:C}
Every abstract rank two $L$-volcano occurs as an unmarked
ordinary $L$-isogeny component over $A/P$ for infinitely
many primes $P$, with automorphism group $\F_q^\times$
at each vertex, subject to the following two exceptions.
\begin{enumerate}
 \item If $Q=2$, a split volcano of height zero cannot occur.
 \item If $q$ is even, a ramified volcano with a single
 vertex on the crater cannot occur.
\end{enumerate}
\end{lthm}

The two exceptions persist over every finite extension
of $A/P$. The proof of Theorem~\ref{main:C} amounts to
constructing a quadratic order in which the class of a
prime above $L$ has prescribed order in the ideal class
group in the split and ramified cases
(cf.~Theorem~\ref{thm:ranktwoinverse}).

The article is organized as follows. In Section~\ref{sec:background}
we recall some basic facts about Drinfeld modules over finite
fields and introduce the $L$-isogeny graphs considered in this
article. In particular, we describe the cyclic $L$-isogenies
defined over $k$ in terms of the action of Frobenius on the
$L$-torsion and determine the number of edges emanating from
each vertex.

In Section~\ref{sec:isogenyvolcanoes} we first recall the
structure of an $L$-volcano in rank two. We then consider an
ordinary isogeny class of arbitrary rank. Using the description
of Drinfeld modules in terms of fractional ideals, we determine
when two vertices belong to the same connected component.
We also describe the connected components lying above a given
unmarked component upon imposing a level structure.
In Section~\ref{sec:model} we describe the vertices and edges
of a connected component in terms of lattices at $L$. This
allows us to determine the crater, the depth of each vertex
and the height of the component, thereby completing the proof
of Theorem~\ref{main:A}.

In Section~\ref{sec:inverse} we turn to the inverse volcano
problem. We show that every $L$-volcano of rank $r$ occurs
as a connected component of an ordinary $L$-isogeny graph
over $A/P$ for infinitely many primes $P$. Moreover, we show
that the marked graphs above a given component at finitely
many prescribed levels can be realized simultaneously,
preserving the action of Frobenius.

In Section~\ref{sec:ranktwoinverse} we apply the results of
Section~\ref{sec:inverse} to prove Theorem~\ref{main:C}.
We first construct a quadratic order giving rise to the
prescribed crater and subsequently choose the order at $L$
to obtain the desired height. In Section~\ref{sec:higher}
we study the restrictions imposed by the lengths of closed
directed walks on the size of a connected component. For
$r\geq3$ we construct $L$-volcanoes whose craters are directed
cycles of arbitrarily large length. We also give an example
in rank three in which the edges between the vertices of
depths one and two are described by the incidence relation
between the points and lines of $\mathbb P^2(\F_q)$.

In Section~\ref{sec:recognition} we prove Theorem~\ref{main:B}.
We show that the number of vertices of a component gives
bounds on the arithmetic data required to describe it.
Using these bounds, we give an algorithm for determining
all possible connected components with a prescribed number
of vertices, without imposing any bound on $\deg P$.

Finally, in Section~\ref{sec:examples} we give explicit
examples in ranks two and three illustrating the effect
of imposing a $\Gamma_0(N)$, $\Gamma_1(N)$ or full level
structure. We compute the number of vertices and connected
components, their periods and the lengths of the Frobenius
orbits on both the vertices and the connected components.

\subsection*{Use of artificial intelligence.}
The author used ChatGPT Astra as an exploratory tool to study related papers and for verifying references. The author also corrected some of the arguments in the initial draft and polished some of the wording in the paper.

\section{Drinfeld modules and isogeny graphs}\label{sec:background}

Throughout, $q$ is a power of a prime $p$, $A=\F_q[T]$ and
$F=\F_q(T)$. By a prime of $A$ we mean a monic irreducible
polynomial. For $0\ne a\in A$, set $|a|:=q^{\deg a}$.

Let $k=\F_{q^n}$ be equipped with a homomorphism of
$\F_q$-algebras $\gamma\colon A\to k$. Set $\theta:=\gamma(T)$
and let $P$ be the minimal polynomial of $\theta$ over $\F_q$.
The ideal $\ker\gamma=(P)$ is called the \emph{$A$-characteristic}
of $k$. Since $A/(P)\simeq\F_q(\theta)\subseteq k$, the degree $d:=\deg P$ divides $n$. Fix an algebraic closure $\ol k$ of $k$ and
set $G_k:=\Gal(\ol k/k)$. Let $L\ne P$ be a prime of $A$ and
$N$ a monic nonconstant polynomial coprime to $PL$. Set
$Q:=|L|$ and $B:=A/N$.

We recall a few facts about Drinfeld modules. We refer to
\cite{Papikian,ABCLNP} for further details. Denote by $k\{\tau\}$
the ring of twisted polynomials with coefficients in $k$, where
$\tau c=c^q\tau$ for $c\in k$. The correspondence
\[
 f=\sum_{i=0}^m a_i\tau^i\longmapsto
 f(X)=\sum_{i=0}^m a_iX^{q^i}
\]
identifies $k\{\tau\}$ with the ring of $\F_q$-linear polynomials
over $k$ under addition and composition. For $a_m\ne 0$, set
\[
 \begin{aligned}
 \deg_\tau(f)&:=m\\
 \operatorname{ht}_\tau(f)&:=\min\{i\mid a_i\ne 0\}\\
 \partial(f)&:=a_0.
 \end{aligned}
\]
The constant term map $\partial\colon k\{\tau\}\to k$ is a
homomorphism of $\F_q$-algebras. Since $f'(X)=\partial(f)$,
the polynomial $f(X)$ is separable precisely when
$\operatorname{ht}_\tau(f)=0$.

\begin{definition}\label{def:Drinfeld}
A \emph{Drinfeld module} of rank $r\geq1$ over $k$ is a
homomorphism of $\F_q$-algebras $\phi\colon A\to k\{\tau\}$
such that
\[
 \phi_T=\theta+g_1\tau+\cdots+g_r\tau^r
\]
where $g_i\in k$ and $g_r\ne0$. Here $\phi_a$ denotes the
image of $a$ under $\phi$.
\end{definition}

For $0\ne a\in A$, we have $\partial(\phi_a)=\gamma(a)$ and
$\deg_\tau(\phi_a)=r\deg a$. Given a field $k\subseteq K\subseteq
\ol k$, denote by $\phi(K)$ the additive group of $K$ with the
$A$-module structure defined by $a\cdot x=\phi_a(x)$. Set
\[
 \phi[a]:=\phi[a](\ol k)=\{x\in\ol k\mid\phi_a(x)=0\}.
\]
If $P\nmid a$, then $\phi_a(X)$ is separable of degree $|a|^r$.
By \cite[Proposition~3.13]{ABCLNP} and the Chinese remainder
theorem, $\phi[a]\simeq(A/a)^r$ as $A$-modules.

There is an integer $1\leq h_\phi\leq r$, called the \emph{height}
of $\phi$, such that $\operatorname{ht}_\tau(\phi_P)=dh_\phi$.
For all $m\geq1$ we have
\[
 \phi[P^m]\simeq(A/P^m)^{r-h_\phi}
\]
(cf.~\cite[Remark~3.14]{ABCLNP}).

\begin{definition}\label{def:ordinary}
We say that $\phi$ is \emph{ordinary} if $h_\phi=1$ and
\emph{supersingular} if $h_\phi=r$.
\end{definition}

Thus $\phi$ is ordinary precisely when the coefficient of
$\tau^d$ in $\phi_P$ is nonzero, or equivalently when
$\dim_{A/P}\phi[P]=r-1$.

Let $\phi$ and $\psi$ be Drinfeld modules over $k$. A
\emph{morphism} $f\colon\phi\to\psi$ over $k$ is an element
$f\in k\{\tau\}$ satisfying $f\phi_a=\psi_af$ for all $a\in A$.
It suffices to verify this equality for $a=T$. A nonzero
morphism is called an \emph{isogeny}. Denote by $\Hom_k(\phi,\psi)$
the $A$-module of morphisms, where $a\cdot f=f\phi_a$. Set
\[
 \begin{aligned}
 \End_k(\phi)&:=\Hom_k(\phi,\phi)\\
 D_\phi&:=\End_k^0(\phi)=\End_k(\phi)\otimes_A F.
 \end{aligned}
\]
Isogenous Drinfeld modules have the same rank and height. Indeed,
compare the highest powers of $\tau$ in $f\phi_T=\psi_Tf$ and
the lowest powers in $f\phi_P=\psi_Pf$. Since the units of
$k\{\tau\}$ are the elements of $k^\times$, we have
$\phi\simeq_k\psi$ if and only if for some $c\in k^\times$
\[
 \psi_T=c^{-1}\phi_Tc
 =\theta+\sum_{i=1}^r c^{q^i-1}g_i\tau^i.
\]

The element $\pi:=\tau^n$ is central in $k\{\tau\}$ and is
called the \emph{Frobenius endomorphism} of $\phi$. The group
$G_k$ acts $A$-linearly on $\phi(\ol k)$ and is topologically
generated by the arithmetic Frobenius $\Frob_k$, which sends $x$
to $x^{q^n}=\pi(x)$. Thus a finite $A$-submodule $D$ of
$\phi(\ol k)$ is $G_k$-stable if and only if $\pi(D)=D$.

For a prime $\ell$ of $A$, let $A_\ell=\varprojlim_m A/\ell^m$
and denote its fraction field by $F_\ell$.

\begin{definition}
Let $\ell\ne P$. The \emph{$\ell$-adic Tate module} of $\phi$
and the associated \emph{rational Tate module} are defined by
\[
 \begin{aligned}
 T_\ell(\phi)&:=\varprojlim_m\phi[\ell^m]\\
 V_\ell(\phi)&:=T_\ell(\phi)\otimes_{A_\ell}F_\ell
 \end{aligned}
\]
where the transition maps are given by $\phi_\ell$.
\end{definition}

The $A_\ell$-module $T_\ell(\phi)$ is free of rank $r$.
Projection onto the $m$-th coordinate induces an isomorphism
\[
 T_\ell(\phi)/\ell^mT_\ell(\phi)\xrightarrow{\sim}\phi[\ell^m]
\]
(cf.~\cite[Section~3.4]{ABCLNP}). The action of $G_k$ on the
torsion points gives rise to the representation
\[
 \widehat\rho_{\phi,\ell}\colon G_k\longrightarrow
 \Aut_{A_\ell}(T_\ell(\phi))\simeq\GL_r(A_\ell).
\]
Its reduction modulo $\ell^m$ is the representation on
$\phi[\ell^m]$. We also write $\pi$ for the action of $\Frob_k$
on $T_\ell(\phi)$ and $V_\ell(\phi)$.

A morphism $f\colon\phi\to\psi$ over $k$ induces a
$G_k$-equivariant map $T_\ell(f)$ by applying $f$ to each
coordinate. We recall Tate's isogeny theorem for Drinfeld
modules (cf.~\cite[Theorem~4.17]{ABCLNP}).

\begin{theorem}\label{thm:Tate}
Let $\phi$ and $\psi$ be Drinfeld modules over $k$ and
$\ell\ne P$. The map $f\otimes b\mapsto bT_\ell(f)$ induces
an isomorphism
\[
 \Hom_k(\phi,\psi)\otimes_A A_\ell
 \xrightarrow{\sim}
 \Hom_{A_\ell[G_k]}(T_\ell(\phi),T_\ell(\psi)).
\]
\end{theorem}

Taking $\psi=\phi$, we identify $\End_k(\phi)\otimes_A A_\ell$
with the centralizer of $\pi$ in $\End_{A_\ell}(T_\ell(\phi))$.

\begin{definition}\label{def:cyclicisogeny}
A \emph{cyclic $L$-isogeny} is a separable isogeny
$f\colon\phi\to\psi$ for which $\ker(f)(\ol k)\simeq A/L$
as $A$-modules.
\end{definition}

Denote by $\mathcal L_L(\phi)$ the set of lines in the
$A/L$-vector space $\phi[L]$ and by $\mathcal L_L(\phi)^\pi$
the subset of lines stable under $\pi$. Each cyclic $L$-isogeny
over $k$ with source $\phi$ has kernel in $\mathcal L_L(\phi)^\pi$.
Conversely, given $D\in\mathcal L_L(\phi)^\pi$, set
\[
 f_D(X):=\prod_{x\in D}(X-x).
\]
Since $D$ is an $\F_q$-vector space stable under $G_k$, the
polynomial $f_D(X)$ is $\F_q$-linear, separable and defined
over $k$. By \cite[Proposition~4.6]{ABCLNP}, there is a unique
Drinfeld module $\psi:=\phi/D$ over $k$ such that
$f_D\phi_T=\psi_T f_D$.

Since $D\subseteq\phi[L]$, there is a unique
$f_D^\vee\in k\{\tau\}$ such that $f_D^\vee f_D=\phi_L$.
Indeed, the remainder on right division of $\phi_L$ by $f_D$
vanishes on $D$ and has degree less than $\#D$ as a polynomial
in $X$. From
\[
 f_D^\vee\psi_T f_D=\phi_L\phi_T=\phi_T f_D^\vee f_D
\]
we deduce that $f_D^\vee\colon\psi\to\phi$ is an isogeny.
Likewise $f_Df_D^\vee=\psi_L$. The restriction of $f_D$ to
$\phi[L]$ induces an isomorphism
\[
 \phi[L]/D\xrightarrow{\sim}\ker(f_D^\vee)(\ol k).
\]
In fact, if $f_D(x)=y$ and $f_D^\vee(y)=0$, then $\phi_L(x)=0$.
Thus $\ker(f_D^\vee)(\ol k)\simeq(A/L)^{r-1}$, and $f_D^\vee$
is a cyclic $L$-isogeny if and only if $r=2$.

We follow the conventions of \cite[Section~2]{LM26} and
\cite[Section~2.3]{DV}.

\begin{definition}
A \emph{directed multigraph} $X$ consists of a set of vertices
$V(X)$, a set of edges $E(X)$ and two maps $o,t\colon E(X)\to
V(X)$ giving the origin and terminus of each edge.
\end{definition}

All graphs considered here are finite. We allow loops and
parallel edges. For $v\in V(X)$ set $E_X^+(v):=o^{-1}(v)$ and
$E_X^-(v):=t^{-1}(v)$. Their cardinalities are the outdegree
$\deg_X^+(v)$ and indegree $\deg_X^-(v)$, respectively.
The number of edges from $v$ to $w$ is
$\#(E_X^+(v)\cap E_X^-(w))$.

A directed path of length $m$ is a sequence of edges
$e_1,\ldots,e_m$ with $t(e_i)=o(e_{i+1})$ for $1\leq i<m$.
We allow repetitions and paths of length zero. A path is
\emph{closed} if its endpoints coincide. A connected component
is a component of the underlying undirected graph.

\begin{definition}\label{def:isogenygraph}
The vertices of the \emph{$L$-isogeny graph}
$\mathcal G_L^{(r)}(k)$ are the $k$-isomorphism classes of
Drinfeld modules of rank $r$ over $k$. Choose a representative
$\phi$ of each class. For each $D\in\mathcal L_L(\phi)^\pi$
there is one edge
\[
 [\phi]\xrightarrow{\;e_D\;}[\phi/D].
\]
\end{definition}

Distinct kernels give distinct edges even when their targets
are isomorphic. A $k$-isomorphism $u\colon\phi\to\psi$ induces
a bijection $D\mapsto u(D)$ on the sets of stable lines and
an isomorphism $\phi/D\simeq_k\psi/u(D)$. Thus the graph is
well defined up to isomorphism.

For $c\in A/L$, let $V_c(\phi)$ be the $c$-eigenspace of
$\pi$ on $\phi[L]$ and set $m_c(\phi):=\dim_{A/L}V_c(\phi)$.

\begin{proposition}\label{prop:outdegree}
For each vertex $[\phi]$ of $\mathcal G_L^{(r)}(k)$ we have
\[
 \deg^+([\phi])
 =\sum_{c\in(A/L)^\times}\frac{Q^{m_c(\phi)}-1}{Q-1}
 \leq\frac{Q^r-1}{Q-1}.
\]
The upper bound is attained if and only if $\pi$ acts
as a scalar on $\phi[L]$.
\end{proposition}

\begin{proof}
Each stable line belongs to exactly one eigenspace, and $\pi$
is invertible on $\phi[L]$. Counting the lines in each
eigenspace gives the formula. The upper bound is the number
of all lines in $\phi[L]$. If every line is stable, choose a
basis $v_1,\ldots,v_r$ and write $\pi v_i=c_i v_i$. For
$i\ne j$ the vector $v_i+v_j$ is also an eigenvector, whence
$c_i=c_j$. The converse is clear.
\end{proof}

Since height is invariant under isogenies, the ordinary vertices
form a union of connected components. For an ordinary
$k$-isogeny class $\mathcal C$, denote by $\mathcal G_L(\mathcal C)$
the subgraph induced by the vertices in $\mathcal C$.

Let $\chi_\phi(X):=\det(X\operatorname{Id}-\pi\mid V_\ell(\phi))$.
This polynomial belongs to $A[X]$ and is independent of
$\ell\ne P$. Two Drinfeld modules over $k$ are $k$-isogenous
if and only if they have the same characteristic polynomial
of Frobenius (cf.~\cite[Chapter~4]{Papikian} and
\cite[Section~5.1]{ABCLNP}).

Set $E:=F(\pi)$ and let $m_\pi(X)$ denote the minimal
polynomial of $\pi$ over $F$. We recall the following result
(cf.~\cite[Chapter~4]{Papikian} and \cite[Section~2]{KKP}).

\begin{theorem}\label{thm:endalg}
Let $\phi$ have rank $r$ and height $h_\phi$. Then $E$ has a
unique place above infinity and $D_\phi$ is a central division
algebra over $E$. There is a unique finite prime $\mathfrak P$
of $E$ at which $\pi$ has positive valuation, and it lies above
$P$. Setting $s^2=[D_\phi:E]$, we have
\[
 \begin{aligned}
 r&=s[E:F]\\
 \chi_\phi(X)&=m_\pi(X)^s\\
 h_\phi&=s[E_{\mathfrak P}:F_P].
 \end{aligned}
\]
\end{theorem}

\begin{corollary}\label{cor:ordinaryendomorphism}
Suppose that $\phi$ is ordinary. Then $D_\phi=F(\pi)$ is a
separable extension of $F$ of degree $r$, $\chi_\phi(X)$ is
irreducible over $F$ and $\End_{\ol k}(\phi)=\End_k(\phi)$.
\end{corollary}

\begin{proof}
Since $h_\phi=1$, Theorem~\ref{thm:endalg} gives $s=1$. Thus
$D_\phi=E$, $[E:F]=r$ and $\chi_\phi=m_\pi$. Over the extension
of $k$ of degree $p$, the module remains ordinary and its
Frobenius is $\pi^p$. Hence $[F(\pi^p):F]=r$. If $m_\pi$ were
inseparable it would be of the form $g(X^p)$ with $\deg g<r$,
a contradiction.

Let $u=\sum_i c_i\tau^i\in\End_{\ol k}(\phi)$ and choose a
finite extension $k'/k$ containing the coefficients of $u$.
Since $\phi$ is ordinary over $k'$, the ring $\End_{k'}(\phi)$
is commutative. In particular $u\pi=\pi u$. Comparing the
coefficients of $\tau^{n+i}$, we obtain $c_i=c_i^{q^n}$ for
every $i$. Thus $u$ is defined over $k$.
\end{proof}

Fix an ordinary $k$-isogeny class $\mathcal C$ and write
$\chi_{\mathcal C}$ for its characteristic polynomial of
Frobenius. Identifying the image of $X$ in $F[X]/(\chi_{\mathcal C})$
with $\pi$ identifies the rational endomorphism algebra of
each member of $\mathcal C$ with $E$.

\begin{definition}
An \emph{$A$-order} in $E$ is a subring containing $A$ which
is finitely generated over $A$ and spans $E$ over $F$.
\end{definition}

Let $\mathcal O$ be the integral closure of $A$ in $E$. The
\emph{Frobenius order} $R:=A[\pi]$ has $A$-basis
$1,\pi,\ldots,\pi^{r-1}$. For each $\phi\in\mathcal C$ we have
\[
 R\subseteq\End_k(\phi)\subseteq\mathcal O.
\]
The intermediate order may vary with $\phi$.

\section{Isogeny volcanoes and connected components}\label{sec:isogenyvolcanoes}

Let $\phi_T=\theta+g\tau+\Delta\tau^2$. Recall that
$j(\phi):=g^{q+1}/\Delta$ determines $\phi$ up to isomorphism
over $\ol k$. For $k=A/P$, Caranay, Greenberg and Scheidler
\cite[Section~3, pp.~289--290]{CGS} consider the graph whose
vertices are the $j$-invariants in $k$. The neighbours of $j$
are the roots in $k$ of the modular polynomial $\Phi_L(X,j)$,
counted with multiplicity. We use $k$-isomorphism classes as
in Definition~\ref{def:isogenygraph}.

Suppose that $\phi$ is ordinary. Since $E=F(\pi)$ is quadratic,
$\mathcal O/A$ is free of rank one over $A$. Thus every
$A$-order in $E$ is of the form $A+f\mathcal O$ for a unique
monic $f\in A$. Write
\[
 \begin{aligned}
 A[\pi]&=A+f_\pi\mathcal O\\
 \End_k(\phi)&=A+f_\phi\mathcal O.
 \end{aligned}
\]
Then $f_\phi\mid f_\pi$ and the conductor of $\End_k(\phi)$,
i.e., the largest ideal of $\mathcal O$ contained in it, is
$f_\phi\mathcal O$. The \emph{depth} of $[\phi]$ is
$v_L(f_\phi)$ and the \emph{height} of the component is
$h:=v_L(f_\pi)$. Thus the vertices of depth zero are precisely
those whose endomorphism rings are maximal at $L$.

An edge is \emph{ascending}, \emph{horizontal} or
\emph{descending} according as the depth decreases, remains
the same or increases. Suppose that the automorphism group
at each vertex is $\F_q^\times$. Delete the horizontal
edges and identify each remaining edge with its dual. We
obtain a disjoint union of trees, one rooted at each vertex
of depth zero. We give the precise description
below and justify it in Lemma~\ref{lem:quadraticstructure}.

\begin{definition}\label{def:abstracttwo}
An \emph{abstract rank two $L$-volcano} of height $h\geq0$
is a directed multigraph $X$ with a partition
$V(X)=\coprod_{i=0}^h V_i$ into nonempty sets satisfying the
following conditions.
\begin{enumerate}
 \item The subgraph induced by $V_0$ is called the \emph{crater}.
 Write $V_0=\{v_j\mid j\in\Z/m\Z\}$ with $m=\#V_0$. There are
 $b$ horizontal edges from each $v_j$, given by one of the
 following three cases.
 \begin{enumerate}
  \item If $b=0$, then $m=1$ and there are no horizontal edges.
  \item If $b=1$, then $m=1$ or $2$ and there is one edge
  from $v_j$ to $v_{j+1}$.
  \item If $b=2$, there is one edge from $v_j$ to $v_{j+1}$
  and one from $v_j$ to $v_{j-1}$. These edges are distinct
  even if $v_{j+1}=v_{j-1}$.
 \end{enumerate}
 \item All other edges join consecutive levels. If $v\in V_i$
 and $w\in V_{i+1}$ are adjacent, there is exactly one edge
 in each direction. We call $v$ a \emph{parent} of $w$
 and $w$ a \emph{child} of $v$.
 \item Every vertex of positive depth has exactly one parent.
 If $h>0$, each vertex on the crater has $Q+1-b$ children.
 Each vertex of depth $0<i<h$ has $Q$ children.
\end{enumerate}
Here a vertex in $V_i$ has depth $i$. The subgraph induced by
$V_h$ is called the \emph{floor}. We refer to the cases
$b=0,1,2$ as inert, ramified and split, respectively.
\end{definition}

When $m=1$ the two loops in the split case are dual to each
other. The single loop in the ramified case is its own reverse
(cf.~\cite[Definitions~4.1 and~4.3]{BCP}).

For example, let $q=3$, $L=T$ and $P=T^7+2T^2+1$. In
\cite[Example~7.1]{CGS} the authors consider the Drinfeld
module over $k=A/P$ given by
\[
 \phi_T=\theta+\theta\tau+
 (\theta^3+2\theta^2+2\theta)\tau^2.
\]
The volcano containing $j(\phi)$ has $h=2$, $m=3$ and $b=2$.
Each crater vertex has $Q+1-b=2$ children and each of these
has $Q=3$ children. Thus the three levels have $3$, $6$ and
$18$ vertices, respectively (see Figure~\ref{fig:CGS-volcano}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  crater/.style={
    circle,
    fill=blue!38!black,
    text=white,
    inner sep=0pt,
    minimum size=19pt,
    font=\small
  },
  middle/.style={
    circle,
    draw=teal!70!black,
    fill=teal!80!black,
    inner sep=0pt,
    minimum size=9pt
  },
  floorvertex/.style={
    circle,
    draw=blue!38!black,
    fill=white,
    line width=.9pt,
    inner sep=0pt,
    minimum size=7pt
  },
  branch/.style={
    draw=blue!20!black!72,
    line width=.75pt
  },
  horizontal/.style={
    draw=blue!38!black,
    line width=1.1pt
  },
  rowlabel/.style={
    anchor=east,
    align=right,
    font=\small,
    inner sep=0pt
  }
]

\node[rowlabel] at (-6.1,0)
  {\textbf{Crater}\\[2pt]$\#V_0=3$};

\node[rowlabel] at (-6.1,-1.6)
  {\textbf{Depth one}\\[2pt]$\#V_1=6$};

\node[rowlabel] at (-6.1,-3.2)
  {\textbf{Floor}\\[2pt]$\#V_2=18$};

\foreach \i in {0,1,2} {
  \node[crater] (v\i) at ({3.9*(\i-1)},0)
    {$v_{\i}$};
}

\draw[horizontal] (v0) -- (v1) -- (v2);
\draw[horizontal] (v0) to[out=35,in=145] (v2);

\foreach \i in {0,1,2} {
  \foreach \j in {0,1} {

    \pgfmathsetmacro{\xmid}{3.9*(\i-1)+1.8*(\j-0.5)}

    \node[middle] (w\i\j) at (\xmid,-1.6) {};
    \draw[branch] (v\i) -- (w\i\j);

    \foreach \k in {0,1,2} {
      \node[floorvertex] (u\i\j\k)
        at ({\xmid+0.55*(\k-1)},-3.2) {};
      \draw[branch] (w\i\j) -- (u\i\j\k);
    }
  }
}

\end{tikzpicture}
\caption{The $T$-isogeny volcano in
\cite[Example~7.1]{CGS}. Each edge represents an
isogeny and its dual.}
\label{fig:CGS-volcano}
\end{figure}

We return to an ordinary isogeny class $\mathcal C$ of rank
$r\geq2$. A \emph{fractional $R$-ideal} is a finitely generated
$R$-submodule $I$ of $E$ such that $FI=E$. For two such ideals
set
\[
 (J:I):=\{x\in E\mid xI\subseteq J\}.
\]
We use the parametrization of the isomorphism classes in
$\mathcal C$ due to Karemaker, Katen and Papikian
\cite[Theorem~B]{KKP}, with the correction in \cite{Correction}.
To describe the edges we shall also need the maps on torsion.
The following argument applies to fractional ideals which need
not be invertible.

\begin{proposition}\label{prop:ideals}
The category of Drinfeld modules in $\mathcal C$ with
$k$-morphisms is equivalent to that of fractional $R$-ideals
with morphisms $I\to J$ given by multiplication by elements
of $(J:I)$. If $\phi$ corresponds to $I$ and $P\nmid a$,
then
\[
 \phi[a]\simeq I/aI
\]
compatibly with morphisms. In particular, Frobenius acts by
multiplication by $\pi$.
\end{proposition}

\begin{proof}
By \cite[Theorem~B]{KKP} and \cite{Correction}, we may
choose $\phi_0\in\mathcal C$ with $\End_k(\phi_0)=R$. Set
$\mathcal D:=k\{\tau\}$. For a nonzero ideal $\mathfrak a$
of $R$, let $u_{\mathfrak a}$ be the monic generator of
the left ideal $\mathcal D\mathfrak a$. Every member of
$\mathcal C$ is $k$-isomorphic to the target $\phi_{\mathfrak a}$
of some $u_{\mathfrak a}\colon\phi_0\to\phi_{\mathfrak a}$.
By \cite[Proposition~4.5]{KKP},
\begin{equation}\label{eq:kernelideal}
 R\cap\mathcal D u_{\mathfrak a}=\mathfrak a.
\end{equation}

After tensoring the morphism groups with $F$, every isogeny
is invertible. A rational morphism from $\phi_{\mathfrak a}$
to $\phi_{\mathfrak b}$ therefore has the form
$f=u_{\mathfrak b}xu_{\mathfrak a}^{-1}$ for a unique $x\in E$.
In the division ring of fractions of $\mathcal D$ we have
\[
 \begin{aligned}
 f\in\mathcal D
 &\Longleftrightarrow u_{\mathfrak b}x\in\mathcal D u_{\mathfrak a}\\
 &\Longleftrightarrow \mathfrak b x\subseteq\mathcal D u_{\mathfrak a}\\
 &\Longleftrightarrow x\mathfrak b\subseteq\mathfrak a.
 \end{aligned}
\]
The second equivalence follows from
$\mathcal D u_{\mathfrak b}=\mathcal D\mathfrak b$. For the last,
note that $\mathcal D\cap E=\End_k(\phi_0)=R$ and apply
\eqref{eq:kernelideal}.

To obtain a map in the direction of the isogeny, set
$J^*:=(R:J)$. We claim that $J^{**}=J$. Let $\lambda\colon E\to F$
send an element to the coefficient of $\pi^{r-1}$ in the basis
$1,\pi,\ldots,\pi^{r-1}$. The matrix of the pairing
$(x,y)\mapsto\lambda(xy)$ has ones on the antidiagonal and zeros
above it. Its determinant is a unit in $A$, whence
\[
 R=\{x\in E\mid\lambda(xR)\subseteq A\}.
\]
Since $RJ=J$, we obtain $J^*=\{x\in E\mid\lambda(xJ)\subseteq A\}$.
Thus $J^*$ is the $A$-dual of $J$. The claim follows since $J$
is free of finite rank over $A$.

It follows that
\[
 x\mathfrak b\subseteq\mathfrak a
 \Longleftrightarrow x\mathfrak a^*\subseteq\mathfrak b^*.
\]
We associate $I=\mathfrak a^*$ to $\phi_{\mathfrak a}$ and
multiplication by $x$ to $f$. This respects composition. Every
fractional ideal $I$ occurs up to scaling, since for a suitable
$0\ne c\in A$ we have $\mathfrak a=cI^*\subseteq R$ and
$\mathfrak a^*=c^{-1}I$.

Taking the source to be $\phi_0$ gives
$I\simeq\Hom_k(\phi_0,\phi_{\mathfrak a})$. For each prime
$\ell\ne P$ fix a generator of the free rank one
$R_\ell:=A_\ell[\pi]$-module $T_\ell(\phi_0)$
(cf.~\cite[p.~2]{Correction}). Since the maps commuting with
Frobenius are precisely the $R_\ell$-linear maps,
Theorem~\ref{thm:Tate} and evaluation at this generator give
\[
 I\otimes_A A_\ell
 \simeq\Hom_{R_\ell}(T_\ell(\phi_0),T_\ell(\phi_{\mathfrak a}))
 \simeq T_\ell(\phi_{\mathfrak a}).
\]
These maps commute with composition by a morphism out of
$\phi_{\mathfrak a}$. Reducing modulo the prime powers dividing
$a$ and applying the Chinese remainder theorem proves the
assertion on torsion.
\end{proof}

Set $W:=\phi[N]\simeq B^r$. A point $x\in W$ has \emph{exact
order $N$} if $\operatorname{Ann}_A(x)=(N)$, or equivalently
if $B\to W$ sending $a$ to $ax$ is injective. We consider
the following level structures, as in the case of elliptic
curves studied in \cite{PV,LM}.

\begin{definition}\label{def:levelstructures}
A \emph{marking} of $\phi$ of level $N$ is one of the
following.
\begin{enumerate}
 \item A $\Gamma_0(N)$-structure is a cyclic submodule
 $C\subseteq W$ isomorphic to $B$.
 \item A $\Gamma_1(N)$-structure is a point $x\in W$ of
 exact order $N$.
 \item A $\Gamma(N)$-structure, or \emph{full level
 structure}, is an ordered $B$-basis of $W$.
\end{enumerate}
\end{definition}

We also call $C$ a line. To see that $C$ is a direct summand
even if $N$ is not squarefree, write a generator of $C$ as
$x=(a_1,\ldots,a_r)$ in a basis of $W$. If all the $a_i$
belonged to $\lambda B$ for some prime $\lambda\mid N$, then
$(N/\lambda)x=0$. Thus the $a_i$ generate the unit ideal.
Choosing $b_i\in B$ with $\sum_i b_i a_i=1$, we obtain a
retraction $W\to C$ by sending $(y_i)$ to $(\sum_i b_i y_i)x$.

Taking the first vector of a basis and then the line generated
by this vector gives the two forgetful maps. The generators
of a line $Bx$ are precisely the points $ux$ for $u\in B^\times$.
Denote by $\mathcal S(W)$ the set of markings of the given
type. In the unmarked case $\mathcal S(W)$ is a singleton.

\begin{definition}\label{def:markediso}
Two pairs $(\phi,s)$ and $(\psi,s')$ are \emph{isomorphic over
$k$} if there is a $k$-isomorphism $u\colon\phi\to\psi$ with
$u(s)=s'$. The vertices of the graph with level structure are
the isomorphism classes of such pairs. For each
$D\in\mathcal L_L(\phi)^\pi$ we have an edge
\[
 [\phi,s]\longrightarrow [\phi/D,f_D(s)].
\]
\end{definition}

Here the markings are defined over $\ol k$, while the isogenies
and isomorphisms are defined over $k$. Since $(L,N)=1$, the
map $f_D$ induces an isomorphism on $N$-torsion. In rank two
an edge followed by its dual carries $s$ to $Ls$. This fixes
a line but need not fix a point or a basis.

By Proposition~\ref{prop:ideals}, a marked vertex is represented
by a pair $(I,s)$ with $s\in\mathcal S(I/NI)$. The pairs
$(I,s)$ and $(J,s')$ represent the same vertex precisely when
$J=aI$ and $s'=as$ for some $a\in E^\times$. Here $as$ is the
image of $s$ under multiplication by $a$ from $I/NI$ to $aI/NaI$.
Thus the vertices above $[I]$ are parametrized by
\[
 (I:I)^\times\backslash\mathcal S(I/NI).
\]
Frobenius sends the class of $(I,s)$ to that of $(I,\pi s)$.

\begin{lemma}\label{lem:edges}
The edges from $(I,s)$ are in bijection with the fractional
$R$-ideals $J$ such that $I\subseteq J\subseteq L^{-1}I$ and
$J/I\simeq A/L$ as $A$-modules. The marking on $J$ is the
image of $s$ under $I/NI\to J/NJ$.
\end{lemma}

\begin{proof}
Multiplication by $L$ identifies $L^{-1}I/I$ with $I/LI$.
The inverse image of a line in $I/LI$ is of the form $J/I$.
The line is stable under $\pi$ precisely when $J$ is an
$R$-ideal, since $R=A[\pi]$.

The inclusion $I\hookrightarrow J$ followed by multiplication
by $L$ from $J$ to $I$ is multiplication by $L$ on $I$. Thus
the isogeny corresponding to this inclusion is separable and
its kernel is contained in $\phi[L]$. By Proposition~\ref{prop:ideals},
this kernel is $\ker(I/LI\to J/LJ)=LJ/LI$, the given line.
Since $L$ annihilates $J/I$ and $(L,N)=1$, the map
$I/NI\to J/NJ$ is an isomorphism.
\end{proof}

We count each such $J$ separately, including when two of them
differ by an automorphism of the source fixing $s$.

Let $\mathfrak m$ be a maximal ideal of $R$. Denote by
$R_{\mathfrak m}$ the $\mathfrak m$-adic completion of $R$
and set $I_{\mathfrak m}:=I\otimes_R R_{\mathfrak m}$.
We first determine which of these lattices change under a
cyclic $L$-isogeny.

Let $I\subset J$ represent an edge. Since $J/I\simeq A/L$,
the action of $\pi$ on $J/I$ is given by a scalar $c\in A/L$.
Let $\tilde c\in A$ be a lift of $c$. Then $J/I\simeq
R/\mathfrak m_c$ as $R$-modules, where
$\mathfrak m_c:=(L,\pi-\tilde c)$. Hence
\[
 J_{\mathfrak m}/I_{\mathfrak m}\simeq
 \begin{cases}
 A/L&\text{if }\mathfrak m=\mathfrak m_c\\
 0&\text{otherwise}.
 \end{cases}
\]
Let $\Sigma$ be the set of maximal ideals of $R$ above $L$
with residue field $A/L$. Since
$R/LR\simeq(A/L)[X]/(\ol\chi_{\mathcal C}(X))$, we have
\[
 \Sigma=\{\mathfrak m_c\mid c\in A/L
             \text{ and }\ol\chi_{\mathcal C}(c)=0\}.
\]
In particular, if $\chi_{\mathcal C}$ has no root modulo $L$,
then every vertex is isolated.

\begin{definition}\label{def:fixedtuple}
Given a fractional $R$-ideal $I$, set
$D(I):=(I_{\mathfrak m})_{\mathfrak m\notin\Sigma}$.
Two such tuples $D(I)$ and $D(J)$ are \emph{equivalent} if
$D(J)=aD(I)$ for some $a\in E^\times$ acting on all the
coordinates simultaneously.
\end{definition}

\begin{lemma}\label{lem:chains}
Let $I\subseteq J$ be fractional $R$-ideals. Then $D(I)=D(J)$
if and only if there is a chain of fractional $R$-ideals
\[
 I=I_0\subsetneq I_1\subsetneq\cdots\subsetneq I_t=J
\]
with $I_i/I_{i-1}\simeq A/L$ as $A$-modules for all $i$.
Every such chain has length $t=\log_Q\#(J/I)$.
\end{lemma}

\begin{proof}
Each inclusion in such a chain preserves the tuple. Conversely,
if $D(I)=D(J)$ the finite $R$-module $J/I$ is supported on
$\Sigma$. Its composition factors are therefore of the form
$R/\mathfrak m$ with $\mathfrak m\in\Sigma$. Taking inverse
images of a composition series gives the required chain.
Each factor has cardinality $Q$, proving the last assertion.
\end{proof}

For $D=D(I)$ let $U_D:=\{a\in E^\times\mid aD=D\}$.
Since $N$ is coprime to $L$, the Chinese remainder theorem gives
\begin{equation}\label{eq:localmarkings}
 W:=I/NI\simeq
 \prod_{\mathfrak m\mid N} I_{\mathfrak m}/NI_{\mathfrak m}.
\end{equation}
Thus $D$ determines $W$ and $U_D$ acts on $W$. For a marking
$s\in\mathcal S(W)$ set $U_D(s):=\{a\in U_D\mid as=s\}$.
In the unmarked case $U_D(s)=U_D$.

Let $S$ be the set of primes of $\mathcal O$ lying above the
ideals in $\Sigma$. For $w\in S$ denote by $v_w$ the normalized
valuation at $w$ and set $f_w:=[\mathcal O/w:A/L]$. Several
primes of $\mathcal O$ may lie above a given $\mathfrak m\in\Sigma$
and $f_w$ need not equal one.

If $D(I)=D(J)$, neither $I$ nor $J$ need contain the other.
In order to apply Lemma~\ref{lem:chains} we shall replace $J$
by a scalar multiple containing $I$, without changing $D$ or $s$.

\begin{lemma}\label{lem:units}
The subgroup
\[
 \Lambda_s:=\{(v_w(a))_{w\in S}\mid a\in U_D(s)\}
\]
has finite index in $\Z^S$. If $S\ne\emptyset$, there exists
$\beta\in U_D(s)$ with $v_w(\beta)>0$ for every $w\in S$.
\end{lemma}

\begin{proof}
Fix $w\in S$. Since $\Pic(\mathcal O)$ is finite
(cf.~\cite{Rosen}), some positive power of $w$ is generated
by an element $\alpha_w\in\mathcal O$. Let
$\mathfrak f=(R:\mathcal O)$ be the conductor of $R$ and set
\[
 \mathcal O_{\mathfrak m}:=\mathcal O\otimes_R R_{\mathfrak m}
 \simeq\prod_{w'\mid\mathfrak m}\mathcal O_{w'}
\]
where $\mathcal O_{w'}$ is the valuation ring of $E_{w'}$.
For every $\mathfrak m\notin\Sigma$ the element $\alpha_w$
is a unit in $\mathcal O_{\mathfrak m}$. Replacing it by a
positive power, we may assume that
\[
 \alpha_w\equiv1\pmod{N\mathfrak f\mathcal O_{\mathfrak m}}
 \quad\text{for all }\mathfrak m\notin\Sigma.
\]
Indeed, only finitely many congruences are nontrivial and
the corresponding rings are finite. Since
$\mathfrak f\mathcal O_{\mathfrak m}\subseteq R_{\mathfrak m}$,
we have $\alpha_w^{\pm1}-1\in NR_{\mathfrak m}$. Thus
$\alpha_w$ preserves $I_{\mathfrak m}$ for every
$\mathfrak m\notin\Sigma$ and acts trivially on $W$ by
\eqref{eq:localmarkings}.

It follows that $\alpha_w\in U_D(s)$ and its valuation vector
is a positive multiple of the $w$-th standard basis vector.
This proves the first assertion. For the second take
$\beta=\prod_{w\in S}\alpha_w$.
\end{proof}

Recall that a directed graph is \emph{strongly connected} if
there is a directed path from each vertex to every other vertex.
If such a graph has an edge, its \emph{period} is the greatest
common divisor of the lengths of its nonconstant closed directed
paths.

\begin{theorem}\label{thm:main}
Let $\mathcal C$ be an ordinary $k$-isogeny class of rank $r$.
The following assertions hold for the $L$-isogeny graph of
$\mathcal C$ with or without level structure.
\begin{enumerate}
 \item The vertices represented by $(I,s)$ and $(J,s')$ lie
 in the same component if and only if $D(J)=aD(I)$ and
 $s'=as$ for some $a\in E^\times$.
 \item Let $D=D(I)$. The components lying above the unmarked
 component of $[I]$ are in bijection with the $U_D$-orbits
 on $\mathcal S(W)$.
 \item If $\Sigma=\emptyset$, every vertex is isolated.
 Otherwise each component is strongly connected and the period
 of the component containing $(I,s)$ is the positive generator
 of the subgroup
 \[
  \left\{\sum_{w\in S} f_w v_w(a)\ \middle|\ a\in U_D(s)\right\}
  \subseteq\Z.
 \]
\end{enumerate}
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:edges}, an edge is represented by an
inclusion $I\subset J$ with $J/I\simeq A/L$. It preserves
$D(I)$ and, under \eqref{eq:localmarkings}, the marking.
Changing representatives multiplies both by the same scalar.
This proves the necessity in (1).

Conversely, after replacing $(J,s')$ by $(a^{-1}J,a^{-1}s')$,
we may assume that $D(I)=D(J)=D$ and $s=s'$. If $\Sigma$ is
empty then $I$ and $J$ agree at every maximal ideal of $R$,
so $I=J$. Suppose that $\Sigma\ne\emptyset$ and choose
$\beta\in U_D(s)$ as in Lemma~\ref{lem:units}. Since $I$ and
$J$ are full $A$-lattices in $E$, there exists $0\ne c\in A$
such that $c\mathcal OI\subseteq J$. Choose $n$ large enough
that $nv_w(\beta)\geq v_w(c)$ for every $w\in S$. Then
$\beta^n/c\in\mathcal O_{\mathfrak m}$ for $\mathfrak m\in\Sigma$,
whence
\[
 \beta^n I_{\mathfrak m}\subseteq
 c\mathcal O_{\mathfrak m}I_{\mathfrak m}\subseteq J_{\mathfrak m}.
\]
For $\mathfrak m\notin\Sigma$ we have
$\beta^n I_{\mathfrak m}=I_{\mathfrak m}=J_{\mathfrak m}$.
Consequently $I\subseteq\beta^{-n}J$ and $D(\beta^{-n}J)=D$.
By Lemma~\ref{lem:chains}, there is a directed path from
$(I,s)$ to $(\beta^{-n}J,s)$, which represents $(J,s)$
since $\beta$ fixes $s$. Interchanging $I$ and $J$ proves
strong connectivity. For fixed $D$, assertion (1) identifies
the components with the orbits of $U_D$ on $\mathcal S(W)$,
proving (2). Frobenius acts on this orbit space by sending the
orbit of $s$ to that of $\pi s$, since its action on $W$
commutes with $U_D$.

It remains to compute the period. For $u\in U_D$ set
$\ell(u):=\sum_{w\in S} f_wv_w(u)$. We claim that if
$uI\subseteq I$, then
\begin{equation}\label{eq:indexperiod}
 \#(I/uI)=Q^{\ell(u)}.
\end{equation}
Set $\widetilde I:=\mathcal OI$. Since multiplication by $u$
identifies $\widetilde I/I$ with $u\widetilde I/uI$, computing
$[\widetilde I:uI]$ in two ways gives
\[
 [I:uI]=[\widetilde I:u\widetilde I]
       =\prod_{w\in S}Q^{f_wv_w(u)}.
\]
The last equality follows by factoring the ideal $u\mathcal O$,
since $u$ is a unit at every finite prime outside $S$.

A closed directed path of length $t$ starting at $(I,s)$ is
represented by a chain from $I$ to $u^{-1}I$ for some
$u\in U_D(s)$. Thus
\[
 Q^t=[u^{-1}I:I]=[I:uI]=Q^{\ell(u)}.
\]
The same argument applies to any vertex of the component.
Conversely, for $u\in U_D(s)$ and $n$ sufficiently large, the
argument above gives $\beta^nI\subsetneq I$ and
$\beta^nuI\subsetneq I$. These inclusions give closed paths of
lengths $n\ell(\beta)$ and $n\ell(\beta)+\ell(u)$, respectively.
Their difference is $\ell(u)$. Thus the lengths of the closed
paths generate $\ell(U_D(s))$, as desired.
\end{proof}

\section{Volcanoes of arbitrary rank}\label{sec:model}

Let $I$ be a fractional $R$-ideal representing a vertex in
$\mathcal G_L(\mathcal C)$. A cyclic $L$-isogeny changes
$I$ only at $L$. To make this precise, set $E_L:=E\otimes_F F_L$
and view
\[
 \begin{aligned}
 J&:=I[1/L]=I\otimes_A A[1/L]\\
 M&:=I_L=I\otimes_A A_L
 \end{aligned}
\]
as submodules of $E_L$. Then $I=J\cap M$, as one sees by
choosing an $A$-basis of $I$ and using $A[1/L]\cap A_L=A$.
An edge from $I$ is given by an inclusion $I\subset I'$ with
$I'/I\simeq A/L$. Thus $I'[1/L]=J$ and $[I'_L:M]=Q$.

For the inverse problem we shall describe the graph without
first choosing a Drinfeld module. The element $\beta$ in the
following definition plays the role of Frobenius at $L$.

\begin{definition}\label{def:data}
A \emph{presentation of rank $r$ at $L$} is a triple
$(E,J,\beta)$ satisfying the following conditions.
\begin{enumerate}
 \item $E/F$ is a separable extension of degree $r$ with a
 unique place above infinity. Denote by $\mathcal O$ the
 integral closure of $A$ in $E$ and set
 $\mathcal O_L=\mathcal O\otimes_A A_L$.
 \item $J$ is the $A[1/L]$-span of an $F$-basis of $E$.
 \item $\beta\in\mathcal O_L^\times$ and $F_L[\beta]=E_L$.
\end{enumerate}
\end{definition}

Set $\mathcal B:=A_L[\beta]$. A full $A_L$-lattice $M$ in
$E_L$ is the $A_L$-span of an $F_L$-basis of $E_L$. We call
$M$ a \emph{$\mathcal B$-lattice} if $\beta M\subseteq M$. The scalars identifying two ideals
with the same localization $J$ must preserve $J$. Set
\[
 \Delta:=\{a\in E^\times\mid aJ=J\}=(J:J)^\times.
\]
Since $(N,L)=1$, the inclusions $I\subset I'\subset J$
identify both $I/NI$ and $I'/NI'$ with $W:=J/NJ$. In
particular, the marking on $W$ is unchanged along the edge.
The group $\Delta$ acts on $\mathcal S(W)$ by multiplication.

\begin{definition}\label{def:volcano}
Associated to a presentation $(E,J,\beta)$ is the following
directed multigraph.
\begin{enumerate}
 \item The vertices are the $\Delta$-orbits of pairs $(M,s)$
 with $M$ a $\mathcal B$-lattice in $E_L$ and
 $s\in\mathcal S(W)$. Here $a\in\Delta$ sends $(M,s)$ to
 $(aM,as)$.
 \item Fix a representative $(M,s)$ of each vertex. For every
 $\mathcal B$-lattice $M'$ containing $M$ with $[M':M]=Q$,
 there is one edge from the class of $(M,s)$ to that of
 $(M',s)$.
\end{enumerate}
A connected component of this graph is called an
\emph{$L$-volcano of rank $r$}.
\end{definition}

Replacing $M$ by $aM$ carries the inclusion $M\subset M'$
to $aM\subset aM'$ of the same index. Thus the graph is well
defined up to isomorphism.

\begin{proposition}\label{prop:forward}
Every connected component of $\mathcal G_L(\mathcal C)$,
with or without level structure, is an $L$-volcano of rank
$r$. This identification preserves the kernels indexing the
edges and commutes with the forgetful maps.
\end{proposition}

\begin{proof}
Fix a vertex represented by $(I,s)$ and take $E=F(\pi)$,
$J=I[1/L]$ and $\beta=\pi$. By Theorem~\ref{thm:endalg} and
Corollary~\ref{cor:ordinaryendomorphism}, the extension $E/F$
is separable of degree $r$ with a unique place above infinity.
Moreover $\pi$ is a unit at $L$ since $L\ne P$. Thus
$(E,J,\pi)$ is a presentation.

For any $\mathcal B$-lattice $M$ choose $t\geq1$ with
$L^tI_L\subseteq M\subseteq L^{-t}I_L$. Since $L^{2t}$
annihilates $L^{-t}I/L^tI$, completion induces an isomorphism
\[
 L^{-t}I/L^tI\xrightarrow{\sim}L^{-t}I_L/L^tI_L.
\]
The inverse image of $M/L^tI_L$ in $L^{-t}I$ is a fractional
$R$-ideal $I'$ since $M$ is stable under $\pi$. By construction
$I'_L=M$ and $I'[1/L]=J$. Hence $I'=J\cap M$.

Taking the same $t$ for two lattices shows that this
correspondence preserves inclusions and indices. By
Lemma~\ref{lem:edges} it therefore preserves the edges.
Since an edge preserves $J$ and the marking on $J/NJ$, the
correspondence identifies entire components and is compatible
with the forgetful maps.
\end{proof}

In rank two a vertex of depth $i$ has local lattice
$C(i)=A_L+L^i\mathcal O_L$ up to a scalar in $E_L^\times$
(see Lemma~\ref{lem:quadraticstructure}). Each inclusion in
\[
 C(i)\subsetneq C(i-1)\subsetneq\cdots\subsetneq C(0)=\mathcal O_L
\]
has index $Q$. Thus $i$ is the length of the quotient
$\mathcal O_LC(i)/C(i)$. In higher rank the enlargement of
$M$ to $\mathcal O_LM$ need not be possible by a succession
of edges.

Indeed, $\mathcal B$ is a product of complete local rings.
If $M\subset M'$ represents an edge, the action on $M'/M$
induces a surjection
\[
 \mathcal B\longrightarrow\End_{A/L}(M'/M)\simeq A/L.
\]
Thus the inclusion changes only one local factor, whose
residue field must be $A/L$. We call the factors with this
residue field \emph{active} and the others \emph{inactive}.
Write $\mathcal B_+$ and $\mathcal B_-$ for their respective
products. The corresponding decompositions are
\[
 \begin{aligned}
 E_L&=E_+\times E_-\\
 \mathcal O_L&=\mathcal O_+\times\mathcal O_-\\
 M&=M_+\times M_-.
 \end{aligned}
\]
Thus $M_-$ is unchanged along an edge. Conversely, every
inclusion of $\mathcal B_+$-lattices can be refined to a
chain of inclusions of index $Q$, since every simple
$\mathcal B_+$-module is isomorphic to $A/L$ as an $A$-module.
For fixed $M_-$ and $s$, any two lattices $M_+$ and $M'_+$
therefore give vertices in the same component. Both admit
directed paths to the vertex corresponding to $M_++M'_+$.

Consequently we may fix $M_-$ and $s$ and vary $M_+$. Set
\[
 \begin{aligned}
 \Delta_-&:=\{a\in\Delta\mid aM_-=M_-\}\\
 \Delta_s&:=\{a\in\Delta_-\mid as=s\}.
 \end{aligned}
\]
The component is parametrized by the $\mathcal B_+$-lattices
in $E_+$ up to multiplication by $\Delta_s$. In the setting
of Proposition~\ref{prop:forward}, the pair $(J,M_-)$
determines the tuple $D(I)$ of Definition~\ref{def:fixedtuple}.
Thus $\Delta_-=U_D$ and $\Delta_s=U_D(s)$. If there are no
inactive factors, $\Delta_-=\Delta$. If there are no active
factors, each component is an isolated vertex, which we regard
as its own crater, of depth zero.

Suppose henceforth that there is at least one active factor.
The smallest $\mathcal O_+$-lattice containing $M_+$ is
$\mathcal O_+M_+$. Set
$\widetilde M:=(\mathcal O_+M_+)\times M_-$.

\begin{definition}
The \emph{crater} is the subgraph induced by the vertices for
which $\mathcal O_+M_+=M_+$. The \emph{depth} of a vertex
represented by $(M,s)$ is
\[
 d(M):=\log_Q[\widetilde M:M]
      =\len_{A_L}(\mathcal O_+M_+/M_+).
\]
The maximum depth is called the \emph{height} of the volcano.
The vertices at this depth form the \emph{floor}. An edge is
ascending, horizontal or descending according as the depth
decreases, remains the same or increases.
\end{definition}

The depth is well defined since $\widetilde{aM}=a\widetilde M$.
In fact
\[
 \len_{A_L}(\mathcal O_LM/M)
 =d(M)+\len_{A_L}(\mathcal O_-M_-/M_-).
\]
The second term is constant on the component and is zero if
there are no inactive factors. Thus the crater consists of
the vertices minimizing the length on the left.

For the rest of this section we write $M$ for $M_+$.

\begin{lemma}\label{lem:craterdistance}
The depth of a vertex is the length of a shortest directed
path from the vertex to the crater. Every shortest path
starting at $M$ ends at the class of $\mathcal O_+M$.
\end{lemma}

\begin{proof}
Refining $M\subseteq\mathcal O_+M$ gives a path of length
$d(M)$. Conversely, lift a path of length $j$ to the crater
to a chain
\[
 M=M_0\subsetneq M_1\subsetneq\cdots\subsetneq M_j
\]
of inclusions of index $Q$. This is possible since at each
step we may choose the representative obtained at the
preceding step. Since $\mathcal O_+M_j=M_j$, we have
$M\subseteq\mathcal O_+M\subseteq M_j$. Thus
\[
 Q^{d(M)}=[\mathcal O_+M:M]\leq[M_j:M]=Q^j
\]
with equality if and only if $M_j=\mathcal O_+M$.
\end{proof}

Write $\mathcal O_+=\prod_{w\in S}\mathcal O_w$ and let
$\mathfrak p_w$ be the maximal ideal of $\mathcal O_w$.
Set $f_w:=[\mathcal O/w:A/L]$. For each $M$ define the vector
$n(M)=(n_w(M))_{w\in S}$ by
\[
 \mathcal O_+M=\prod_{w\in S}\mathfrak p_w^{-n_w(M)}.
\]
With this convention an enlargement of $M$ can only increase
the coordinates of $n(M)$. On the crater $M=\mathcal O_+M$,
so $n(M)$ determines $M$. Since multiplication by $a\in\Delta_s$
replaces $n_w(M)$ by $n_w(M)-v_w(a)$, set
\[
 \Lambda_s:=\{(v_w(a))_{w\in S}\mid a\in\Delta_s\}.
\]

The group $\Lambda_s$ has finite index in $\Z^S$ for every
presentation. Indeed, for $w\in S$ choose $\alpha\in E^\times$
generating a positive power of $w$, as in Lemma~\ref{lem:units}.
Multiplication by $\alpha$ preserves $\mathcal O[1/L]J$ and
$\mathcal O_-M_-$. The sublattices $J$ and $M_-$ have finite
index in these respective modules. Choose $0\ne b\in A$
annihilating both quotients. Reduction modulo $b$ in each
ambient module gives a finite module on which $\alpha$ acts
invertibly. Some positive power therefore preserves $J$ and
$M_-$ and a further power fixes $s$. Thus $\Lambda_s$ contains
a positive multiple of each coordinate vector $e_w$.

\begin{theorem}\label{thm:layers}
The following assertions hold.
\begin{enumerate}
 \item The height of the volcano is
 \[
  H=\len_{A_L}(\mathcal O_+/\mathcal B_+).
 \]
 Every integer between $0$ and $H$ occurs as a depth.
 \item The crater is the directed Cayley graph on
 $\Z^S/\Lambda_s$ with one edge from $[n]$ to $[n+e_w]$
 for each $w\in S$ with $f_w=1$.
 \item Let $M\subset M'$ represent an edge and set
 $t_w:=n_w(M')-n_w(M)$. Then $0\leq t_w\leq v_w(L)$ and
 \begin{equation}\label{eq:jump}
  d(M')-d(M)=\sum_{w\in S}f_wt_w-1.
 \end{equation}
 The edge is ascending if and only if $M'\subseteq\mathcal O_+M$.
 Each ascending edge decreases the depth by one.
\end{enumerate}
\end{theorem}

\begin{proof}
Since $\mathcal O_+M$ is a product of principal fractional
ideals, we can scale $M$ by an element of $E_+^\times$ so
that $\mathcal O_+M=\mathcal O_+$. This preserves the depth,
although it may change the vertex. If $M$ contains a unit
$u$ of $\mathcal O_+$, then $\mathcal B_+u\subseteq M$ and
\[
 d(M)\leq\len_{A_L}(\mathcal O_+/\mathcal B_+u)
       =\len_{A_L}(\mathcal O_+/\mathcal B_+).
\]

To prove the bound in general, extend scalars to the ring
of integers of a finite unramified extension of $F_L$ with
residue field of cardinality $Q'>r$. The two lengths are
unchanged, since each factor $A_L/LA_L$ of a composition
series becomes a copy of the new residue field. Retain the
same notation after extending scalars.

Since $\mathcal O_+M=\mathcal O_+$, no maximal ideal
$\mathfrak p$ of $\mathcal O_+$ contains $M$. Thus
$(M\cap\mathfrak p)/LM$ is a proper subspace of $M/LM$.
There are at most $r$ such ideals, since
$\mathcal O_+/L\mathcal O_+$ has dimension at most $r$ over
the residue field. Their subspaces cover at most a proportion
$r/Q'<1$ of $M/LM$. An element outside their union lifts to
a unit in $M$. This proves the bound. It is attained by
$M=\mathcal B_+$. A shortest path from this vertex to the
crater passes through every intermediate depth by
Lemma~\ref{lem:craterdistance}.

The description of the vertices on the crater follows from
the action of $\Delta_s$ on $n(M)$. For any edge
$M\subset M'$ we have $LM'\subseteq M$. Consequently
\[
 \mathcal O_+M\subseteq\mathcal O_+M'
 \subseteq L^{-1}\mathcal O_+M.
\]
This gives $0\leq t_w\leq v_w(L)$. Each increase of $n_w$
by one contributes a factor of $Q^{f_w}$ to the index.
Computing $[\mathcal O_+M':M]$ in two ways gives
\[
 Q^{d(M')+1}=[\mathcal O_+M':M]
           =Q^{d(M)+\sum_{w\in S}f_wt_w}.
\]
This proves \eqref{eq:jump}. The depth decreases precisely
when all $t_w$ vanish, i.e., when $M'\subseteq\mathcal O_+M$.

For an edge on the crater $\sum_w f_wt_w=1$, so exactly one
coordinate increases by one and its residue degree is one.
Conversely, each such increase gives an inclusion of
$\mathcal O_+$-lattices of index $Q$.
\end{proof}

The crater need not be connected since the classes of the
$e_w$ with $f_w=1$ need not generate $\Z^S/\Lambda_s$.
The outgoing edges at $M$ correspond to the $\mathcal B_+$-stable
lines in $L^{-1}M/M$. The ascending edges correspond to those
contained in $(L^{-1}M\cap\mathcal O_+M)/M$. For results on the
outgoing isogenies of CM Drinfeld modules in generic
characteristic under additional hypotheses, see
\cite[Theorem~5.17]{Chen}.

By Lemma~\ref{lem:craterdistance}, all shortest paths from
a given vertex to the crater have the same endpoint. We
count the vertices of depth $i$ with a given endpoint.

Choose a uniformizer $\varpi_w$ at each $w\in S$ and write
$\varpi^n=(\varpi_w^{n_w})_{w\in S}$. Fix a representative
$n$ of a class in $\Z^S/\Lambda_s$. The corresponding
crater vertex is represented by $\varpi^{-n}\mathcal O_+$.
Every vertex of depth $i$ with this endpoint has a
representative of the form $M=\varpi^{-n}Y$, where $Y$
is a $\mathcal B_+$-lattice satisfying
\[
 \begin{aligned}
 \mathcal O_+Y&=\mathcal O_+\\
 [\mathcal O_+:Y]&=Q^i.
 \end{aligned}
\]
Denote the set of such lattices by $\mathcal Y_i$.

Let $\mathfrak c$ be the conductor of $\mathcal B_+$ in
$\mathcal O_+$, that is, the largest ideal of $\mathcal O_+$
contained in $\mathcal B_+$. For $Y\in\mathcal Y_i$ we have
\[
 \mathfrak c=\mathfrak c\mathcal O_+Y
 =\mathfrak cY\subseteq Y\subseteq\mathcal O_+.
\]
Thus $\mathcal Y_i$ can be determined by listing the
$\mathcal B_+$-submodules of the finite module
$\mathcal O_+/\mathfrak c$ and retaining those whose
inverse images satisfy the above two conditions.

For fixed $n$, the scalars in $\Delta_s$ preserving
$\varpi^{-n}\mathcal O_+$ are those with $v_w(a)=0$
for all $w\in S$. Since $aJ=J$ and $aM_-=M_-$ already
imply that $v_w(a)=0$ at all finite primes outside $S$,
this group is $U:=\Delta_s\cap\mathcal O^\times$. Thus
two choices of $Y$ give the same vertex precisely when
they belong to the same $U$-orbit. The number of vertices
of depth $i$ is
\[
 [\Z^S:\Lambda_s]\cdot\#(U\backslash\mathcal Y_i).
\]
For $i=0$ this gives $[\Z^S:\Lambda_s]$ vertices on the
crater. In particular, the graph is finite.

To locate the target of an edge $M\subseteq M'$
in this list, let $n'$ be the chosen representative of
$[n(M')]$. Choose $a\in\Delta_s$ with valuation vector
$n(M')-n'$. The target corresponds to the $U$-orbit of
$\varpi^{n'}aM'$ in $\mathcal Y_{d(M')}$.

\begin{example}\label{ex:jump}
Let $E=\F_{q^3}(T)$, let $L$ be linear and set
$J=\mathcal O[1/L]$. Then $E_L/F_L$ is unramified of
degree three and $Q=q$. Choose
$\omega\in\F_{q^3}\setminus\F_q$ and set $\beta=1+L\omega$.
Since $A_L[\beta]=A_L[L\omega]$, we have
\[
 \begin{aligned}
 \mathcal O_L&=A_L\oplus A_L\omega\oplus A_L\omega^2\\
 \mathcal B&=A_L\oplus LA_L\omega\oplus L^2A_L\omega^2.
 \end{aligned}
\]
The residue field of $\mathcal B$ is $A/L$ since its
image in $\mathcal O_L/L\mathcal O_L$ is $A/L$.
Thus $\mathcal B_+=\mathcal B$. On the other hand, the
unique prime of $\mathcal O$ above $L$ has residue degree
three. By Theorem~\ref{thm:layers}, the height is
$1+2=3$ and there are no edges on the crater.

Consider the unmarked graph. Since $L\in\Delta$ and
$v_w(L)=1$, the crater consists of a single vertex
represented by $M=\mathcal O_L$. Since $\beta$ acts as
the identity on $L^{-1}M/M$, each of the $Q^2+Q+1$
lines in this space gives an edge. Its target is
represented by
\[
 M'=M+A_L L^{-1}x
\]
for some $x\in M\setminus LM$. Since $x$ is a unit of
$\mathcal O_L$, we have $\mathcal O_LM'=L^{-1}M$. Thus
\[
 d(M')=\log_Q\frac{[L^{-1}M:M]}{[M':M]}
      =\log_Q\frac{Q^3}{Q}=2.
\]
Since $L^{-1}M\subseteq L^{-1}M'$, the ascending edges
at $M'$ correspond to the stable lines in $L^{-1}M/M'$.
This space has dimension two over $A/L$ and
$\beta$ acts trivially on it. Its $Q+1$ lines therefore
give $Q+1$ ascending edges from $M'$. By
Theorem~\ref{thm:inverse}, this volcano occurs as a
component of an ordinary Drinfeld $L$-isogeny graph.
\end{example}

\section{The inverse problem at fixed rank}\label{sec:inverse}

In this section we prove the converse of
Proposition~\ref{prop:forward}. Given a presentation
$(E,J,\beta)$ of rank $r$ at $L$, we show that every
$L$-volcano associated to it occurs as an ordinary isogeny
component over $A/P$ for infinitely many primes $P$. We also
show that a given component and the marked graphs above it
at finitely many levels can be realized simultaneously with
the same action of Frobenius (cf.~Corollary~\ref{cor:repeat}).

Fix $q$, a prime $L$ of $A$ and an integer $r\geq 2$.
With the notation of Definition~\ref{def:data}, set
$\mathcal B:=A_L[\beta]$ and
\[
 C_J:=(J:J)=\{a\in E\mid aJ\subseteq J\}.
\]
The lattices at $L$ and the inclusions between them depend
only on $\mathcal B$. Thus we seek a Frobenius $\pi$ which
generates $\mathcal B$ over $A_L$ and belongs to $C_J$.
The latter condition implies that multiplication by $\pi$
acts on $J/NJ$. We may prescribe this action by specifying
the image of $\pi$ in $C_J/NC_J$. For
$z\in(C_J/NC_J)^\times$ and a marking $s$ on $J/NJ$,
denote by $zs$ the image of $s$ under multiplication by $z$.

\begin{theorem}\label{thm:inverse}
Let $(E,J,\beta)$ be a presentation of rank $r$ at $L$.
Fix a level $N$ coprime to $L$ and, in the marked case,
an element $z\in(C_J/NC_J)^\times$. For infinitely many
primes $P\nmid LN$ there is an ordinary isogeny class
$\mathcal C$ of rank $r$ over $A/P$ with Frobenius
$\pi$ such that $F(\pi)=E$ and the following assertions hold.
\begin{enumerate}
 \item We have $A_L[\pi]=\mathcal B$ and $\pi J\subseteq J$.
 The association $(M,s)\mapsto(J\cap M,s)$ induces an
 isomorphism from the graph in Definition~\ref{def:volcano}
 onto a union of connected components of the $L$-isogeny
 graph of $\mathcal C$.
 \item In the marked case, Frobenius sends the class of
 $(M,s)$ to that of $(M,zs)$. This holds simultaneously for all three types
 of marking and at every level dividing $N$.
\end{enumerate}
In particular, each $L$-volcano associated to the
presentation occurs as an entire connected component.
\end{theorem}

By the Chinese remainder theorem the images of $z$ at the
distinct prime powers dividing $N$ may be chosen independently.
We shall apply the following lemma to prescribe $\pi$ at
$L$ and at the primes dividing $N$.

\begin{lemma}\label{lem:ray}
Let $\mathfrak f$ be a nonzero ideal of $\mathcal O$ and
let $b\in\mathcal O$ be coprime to $\mathfrak f$. There are
infinitely many primes $P$ of $A$ unramified in $E$ for
which some prime $\mathfrak p$ above $P$ has residue degree
one and admits a generator $\pi$ satisfying
\[
 \pi\equiv b\pmod{\mathfrak f}.
\]
\end{lemma}

\begin{proof}
By class field theory and the Chebotarev density theorem,
the primes of $\mathcal O$ in the ray class of $b\mathcal O$
modulo $\mathfrak f$ have positive Dirichlet density,
see \cite[Section~1]{CFT} and
\cite[Theorem~6.3.1 and Section~6.4]{Cheb}.
The primes of relative residue degree at least two have
Dirichlet density zero. Indeed, the sum of
$\#(\mathcal O/\mathfrak p)^{-1}$ over these primes is
bounded by $r\sum_P|P|^{-2}<\infty$. We may also exclude
the finitely many primes above ramified primes of $A$.

For each remaining prime $\mathfrak p$ in the given ray
class, we have $\mathfrak p=by\mathcal O$ for some
$y\in E^\times$ congruent to $1$ modulo $\mathfrak f$
locally at every prime dividing $\mathfrak f$. Thus
$\pi:=by$ belongs to $\mathcal O$ and satisfies the desired
congruence. At most $r$ primes lie above each $P$ and hence
infinitely many distinct $P$ occur.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:inverse}]
Since $\mathcal B$ is a full $A_L$-lattice in $E_L$,
choose $t\geq1$ such that $L^t\mathcal O_L\subseteq L\mathcal B$.
If $\pi-\beta\in L^t\mathcal O_L$, then $\pi\in\mathcal B$
and the images of $1,\pi,\ldots,\pi^{r-1}$ form a basis
of $\mathcal B/L\mathcal B$. Indeed, their images agree
with those of the corresponding powers of $\beta$.
By Nakayama's lemma $A_L[\pi]=\mathcal B$.

Since $C_J$ is an $A[1/L]$-order in $E$, we may choose a
nonzero $a\in A$ coprime to $L$ such that
$a\mathcal O[1/L]\subseteq C_J$. Choose a lift $c\in C_J$
of $z$ such that $c\equiv1\pmod{\lambda C_J}$ for each
prime $\lambda\mid a$ with $\lambda\nmid N$. This is
possible by the Chinese remainder theorem. In the unmarked
case take $c=1$. In either case the image of $c$ is a unit
modulo $aN\mathcal O[1/L]$.

We have $\mathcal O[1/L]/aN\mathcal O[1/L]\simeq
\mathcal O/aN\mathcal O$ and
$\mathcal O_L/L^t\mathcal O_L\simeq\mathcal O/L^t\mathcal O$.
Since $\beta\in\mathcal O_L^\times$, the prescribed residues
of $\beta$ and $c$ determine a unit modulo
$L^taN\mathcal O$. Applying Lemma~\ref{lem:ray}, we obtain
infinitely many $P\nmid LaN$ and generators $\pi$ of primes
$\mathfrak p$ above $P$ satisfying
\[
 \begin{aligned}
 \pi-\beta&\in L^t\mathcal O_L\\
 \pi-c&\in aN\mathcal O[1/L]\subseteq NC_J.
 \end{aligned}
\]
Consequently $A_L[\pi]=\mathcal B$ and $\pi J\subseteq J$.
In the marked case $\pi$ acts on $J/NJ$ by $z$.

We next show that $\pi$ is the Frobenius of an ordinary
Drinfeld module of rank $r$ over $A/P$. Since
$F_L[\pi]=F_L[\beta]=E_L$ has dimension $r$ over $F_L$,
we have $F(\pi)=E$. The only finite zero of $\pi$ is
$\mathfrak p$ and $\mathcal O/\mathfrak p\simeq A/P$.
It follows that $\Nm_{E/F}(\pi)=\mu P$ for some
$\mu\in\F_q^\times$. Since $E$ has a unique place above
infinity, all conjugates of $\pi$ have the same absolute
value at infinity. Thus
\[
 |\pi|_\infty^r=|\Nm_{E/F}(\pi)|_\infty=|P|.
\]
Therefore $\pi$ is a Weil number of rank $r$ over $A/P$.
By the isogeny theorem of Yu \cite{Yu}, there is a Drinfeld
module $\phi$ of rank $r$ over $A/P$ with Frobenius $\pi$.
The prime $\mathfrak p$ is unramified of residue degree
one over $P$. Hence $[E_{\mathfrak p}:F_P]=1$ and
\cite[Proposition~4.1.10]{Papikian} gives
\[
 h_\phi=\frac{r}{[E:F]}[E_{\mathfrak p}:F_P]=1.
\]
In particular, $\phi$ is ordinary.

For each $\mathcal B$-lattice $M$, multiplication by $\pi$
preserves $I_M:=J\cap M$. As in the proof of
Proposition~\ref{prop:forward}, we have
\[
 \begin{aligned}
 I_M[1/L]&=J\\
 (I_M)_L&=M\\
 I_M/NI_M&\simeq J/NJ.
 \end{aligned}
\]
Thus a scalar identifying two such ideals must preserve
$J$ and hence belong to $\Delta=C_J^\times$. Conversely,
$a\in\Delta$ carries $(I_M,s)$ to $(I_{aM},as)$.
By Lemma~\ref{lem:edges}, the edges correspond to
inclusions of index $Q$. Since the ideals at both ends
of any such inclusion agree upon inverting $L$, the image
is a union of connected components. The congruence
$\pi-c\in NC_J$ gives the asserted action on markings
at every level dividing $N$.
\end{proof}

\begin{corollary}\label{cor:repeat}
Let $\mathcal V$ be an unmarked ordinary $L$-isogeny
component over a finite field of $A$-characteristic $(P_0)$.
Fix finitely many levels coprime to $P_0L$. Then
$\mathcal V$, together with the marked graphs above it
at these levels, their forgetful maps and the action of
Frobenius, occurs over $A/P$ for infinitely many primes $P$.
\end{corollary}

\begin{proof}
Let $\pi_0$ be the original Frobenius and let $N$ be the
least common multiple of the given levels. Choose the
presentation $(E,J,\pi_0)$ of Proposition~\ref{prop:forward}.
Since $\pi_0$ acts invertibly on the finite module $J/NJ$,
some positive power $\pi_0^a$ acts trivially. Thus
$(\pi_0^a-1)J\subseteq NJ$ and $\pi_0^a-1\in NC_J$.
Consequently the image $z$ of $\pi_0$ in $C_J/NC_J$ is
a unit. Apply Theorem~\ref{thm:inverse} with this choice
of $z$ and retain the original inactive lattice $M_-$
and all the markings above $\mathcal V$. The identifications
on $J/NJ$ commute with reduction and with the forgetful maps.
\end{proof}

\section{The inverse volcano problem in rank two}\label{sec:ranktwoinverse}

In this section we prove Theorem~\ref{main:C}. For fixed $q$
and $L$ we determine which abstract rank two $L$-volcanoes
occur as unmarked ordinary isogeny components. We first
construct a quadratic order for which the crater has the
prescribed number of vertices and horizontal edges. We then
choose the order at $L$ to obtain the desired height.

Bambury, Campagna and Pazuki \cite[Theorems~1.1 and~1.2]{BCP}
studied the inverse volcano problem for ordinary elliptic
curves over prime fields. In their result for height zero
the isogeny prime is allowed to vary. For extensions of
prescribed degree see Ghitza, Gupta and Kortge \cite{GGK}.

Let $m$ be the number of vertices on the crater of an
abstract rank two $L$-volcano, $b$ the number of horizontal
edges from each crater vertex and $h$ its height, see
Definition~\ref{def:abstracttwo}. Recall that $Q=|L|$.

\begin{theorem}\label{thm:ranktwoinverse}
Every abstract rank two $L$-volcano occurs as an unmarked
ordinary $L$-isogeny component over $A/P$ for infinitely
many primes $P\ne L$, with automorphism group $\F_q^\times$
at every vertex, subject to precisely the following exceptions.
\begin{enumerate}
 \item If $Q=2$ and $h=0$, then $b=2$ is impossible.
 \item If $q$ is even, then $b=m=1$ is impossible.
\end{enumerate}
Neither exception occurs over any finite extension of $A/P$.
\end{theorem}

We first relate $b$, $m$ and $h$ to the endomorphism
orders of the vertices.

\begin{lemma}\label{lem:quadraticstructure}
Let $E=F(\pi)$ be the Frobenius field of an ordinary
unmarked component of rank two. Let $C$ be the endomorphism
ring of a crater vertex and write
$A_L[\pi]=A_L+L^h\mathcal O_L$.
\begin{enumerate}
 \item The height is $h$. A vertex has depth $i$ if and
 only if its lattice at $L$ is a scalar multiple of
 $C(i):=A_L+L^i\mathcal O_L$ by an element of $E_L^\times$.
 \item We have $b=2$, $1$ or $0$ according as $L$ splits,
 ramifies or remains inert in $E$. If $b>0$, then $m$
 is the order in $\Pic(C)$ of the class of any prime
 $\mathfrak l$ of $C$ of norm $(L)$. If $b=0$, then $m=1$.
 \item If $C^\times=\F_q^\times$, the component is an
 abstract rank two $L$-volcano.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $\mathcal O_L=A_L\oplus A_L\omega$. Let $M$ be a
lattice at $L$. Multiplying by a local scalar, we may
assume that $\mathcal O_LM=\mathcal O_L$. Then $M$
contains a unit of $\mathcal O_L$. Indeed, for each
maximal ideal $\mathfrak m$ of $\mathcal O_L$, the image
of $M\cap\mathfrak m$ in $M/LM$ is a proper subspace.
There are at most two such subspaces and their union
cannot cover $M/LM$. Scaling by the inverse of this unit
we obtain
\[
 A_L[\pi]\subseteq M\subseteq\mathcal O_L.
\]
Since $\mathcal O_L/A_L$ is free of rank one over $A_L$,
we have $M=C(i)$ for some $0\leq i\leq h$. Its multiplier
ring is $C(i)$ and $\len_{A_L}(\mathcal O_L/M)=i$.
If $h>0$, then the image of $L^h\omega$ in
$C(h)/LC(h)$ is nilpotent. Hence $C(h)$ is local with
residue field $A/L$. If $h=0$, all lattices are already stable
under $\mathcal O_L$. The first assertion follows from
Theorem~\ref{thm:layers} if there is an active factor.
Otherwise $h=0$, $L$ is inert and the vertex is isolated.

Fix $J$ as in Definition~\ref{def:volcano}. All crater
vertices have endomorphism ring $C=(J:J)\cap\mathcal O_L$.
In particular $C$ is maximal at $L$. By
Theorem~\ref{thm:layers} each prime of residue degree one
above $L$ gives one horizontal edge. If $L$ is inert,
multiplication by $L$ identifies all crater lattices.
Otherwise, for a prime $\mathfrak l$ of $C$ of norm $(L)$,
the horizontal step corresponds to multiplication of the
ideal by $\mathfrak l^{-1}$. After $a$ such steps we return
to the initial vertex precisely when $\mathfrak l^a$
is principal. Indeed the scalar giving the identification
must preserve $J$ and have valuation $a$ at $\mathfrak l$
and zero at every other prime over $L$. These conditions
are equivalent to generating $\mathfrak l^a$, as one sees
by localizing at every prime of $A$. Since $LC$ is the
product of the two primes above $L$ in the split case
and the square of $\mathfrak l$ in the ramified case,
this step generates the crater in both cases.

If $i<h$, each line in $L^{-1}C(i)/C(i)$ gives an edge
since $L^h\mathcal O_L$ sends $L^{-1}C(i)$ into $C(i)$.
At $i=0$ there are $b$ horizontal edges. For any other
edge from the crater the target $M'$ satisfies
$M'\subsetneq\mathcal O_LM'\subseteq L^{-1}\mathcal O_L$.
Since $[L^{-1}\mathcal O_L:M']=Q$, its depth is one.

For $0<i\leq h$, the unique overlattice of $C(i)$ of index $Q$
contained in $\mathcal O_L$ is
$C(i-1)$. Each of the other $Q$ overlattices contains
$L^{-1}(1+cL^i\omega)$ for some $c\in A_L$. The expression
in parentheses is a unit, so the $\mathcal O_L$-span
is $L^{-1}\mathcal O_L$. The length of its quotient by the
overlattice is $i+1$. For $i<h$ these $Q$ choices give the
descending edges. For $i=h>0$ none is stable under $C(h)$
since the depth cannot exceed $h$. Only the ascending edge
remains. Also every inclusion
$M\subset M'$ of index $Q$ gives a reverse edge via
$M'\subset L^{-1}M$, since $L\in\Delta$ and
$[L^{-1}M:M']=Q$.

Finally suppose $C^\times=\F_q^\times$. The endomorphism
order at every vertex is contained in $C$, so its units
are precisely $\F_q^\times$. If two descending inclusions
$M\subset M'_1$ and $M\subset M'_2$ have the same target
class, choose $a\in\Delta$ with $aM'_1=M'_2$. The unique
ascending inclusion from either $M'_j$ has target
$L^{-1}M$. Thus $aM=M$, so $a\in\F_q^\times$ and
$M'_1=M'_2$. The descending edges therefore have distinct
targets, each with a unique parent. This proves (3).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ranktwoinverse}]
Suppose $h=0$ and $b=2$. By Lemma~\ref{lem:quadraticstructure},
\[
 A_L[\pi]=\mathcal O_L=A_L\times A_L.
\]
The two coordinates of $\pi$ have distinct images in $A/L$,
since otherwise the algebra generated by $\pi$ modulo $L$
would be contained in the diagonal. Both images are nonzero
since $\pi$ is a unit at $L$. This is impossible if $Q=2$.

Suppose $b=m=1$. Then $L$ ramifies and the unique prime
$\mathfrak l$ of $C$ above $L$ is principal. Writing
$\mathfrak l=\alpha C$, we have $\alpha^2C=\mathfrak l^2=LC$.
Thus $\alpha^2=uL$ for some $u\in C^\times$. Since $E$
has a unique place above infinity, every unit of $C$ is
constant. If $q$ is even, the finite constant field of $E$
contains a square root $v$ of $u$. Then $(\alpha/v)^2=L$,
contrary to the separability of $E/F$ since $L$ is not
a square in $F$. Both arguments apply over every finite
extension of $A/P$.

For the converse, we first construct $E$ and $C$ with
the prescribed $b$ and $m$. We shall take $C=A[\alpha]$,
where $\alpha$ is a root of
\[
 f(X)=X^2-tX+M
\]
with $t,M\in A$. Set $D:=\deg M>0$ and use the convention
$\deg 0=-\infty$. If $D$ is odd we require $2\deg t<D$.
If $D$ is even we require $\deg t\leq D/2$ and that
$T^{-D}f(T^{D/2}X)$ have irreducible reduction at infinity.
In either case $f$ is irreducible over $F_\infty$. Indeed,
in the odd case the valuation of a root must be $-D/2$
with $v_\infty(T)=-1$, since otherwise a unique term
of $f(\alpha)$ would have least valuation. In the even
case the assertion follows by reduction. Thus $E=F(\alpha)$
is quadratic with a unique place above infinity.

For $x,y\in A$ not both zero we have
$\Nm_{E/F}(x+y\alpha)=x^2+txy+My^2$ and
\begin{equation}\label{eq:quadraticnorm}
 \deg\Nm_{E/F}(x+y\alpha)=
 \begin{cases}
  2\deg x&\text{if }2\deg x\geq D+2\deg y\\
  D+2\deg y&\text{otherwise}.
 \end{cases}
\end{equation}
Indeed, $\deg(txy)$ is at most the average of $2\deg x$
and $D+2\deg y$. If these two degrees are equal, then
$D$ is even and cancellation would give a root of the
reduced quadratic in $\F_q$. Thus $C^\times=\F_q^\times$
and every nonzero element of $C$ whose norm has degree
less than $D$ belongs to $A$.

\smallskip
\noindent\emph{The split case.}
Set $M=\mu L^m$ with $\mu\in\F_q^\times$. If $D=m\deg L$
is odd, take $t=\mu=1$. If $D$ is even, choose an
irreducible polynomial $X^2-cX+\mu$ over $\F_q$ with
$c\ne0$, by taking the minimal polynomial of an element
of $\F_{q^2}\setminus\F_q$ of nonzero trace. Choose $t$
of degree $D/2$ with leading coefficient $c$ and
$L\nmid t$. The last condition can be achieved by varying
the constant term.

Since $f(X)\equiv X(X-t)\pmod L$ has two distinct roots,
$L$ splits and $C$ is maximal at $L$. Exactly one prime
$\mathfrak l$ above $L$ contains $\alpha$. Comparing
norms gives $\alpha C=\mathfrak l^m$. If
$\mathfrak l^a=(x+y\alpha)C$ for $0<a<m$, then
\[
 \deg\Nm_{E/F}(x+y\alpha)=a\deg L<D.
\]
By \eqref{eq:quadraticnorm}, $y=0$. This is impossible
since the primes above $L$ have equal exponents in $xC$
for $x\in A$. Thus $[\mathfrak l]$ has order $m$.

\smallskip
\noindent\emph{The ramified case.}
Here $\mathfrak l^2=LC$, so $m=1$ or $2$. For $m=1$ we
have excluded even $q$. Take $\alpha^2=\mu L$, where
$\mu\in\F_q^\times$ is chosen to be a nonsquare if
$\deg L$ is even. The polynomial $X^2-\mu L$ is Eisenstein
at $L$ and $\alpha$ generates the ramified prime.

For $m=2$ take $t=L$ and $M=L(1+LT)$. Then $f$ is
Eisenstein at $L$ and $D=2\deg L+1$. If the ramified
prime were principal, its generator would have norm of
degree $\deg L<D$ and hence belong to $A$ by
\eqref{eq:quadraticnorm}. This contradicts the fact that
every nonzero element of $A$ has even valuation at the
ramified prime. Thus $[\mathfrak l]$ has order two.

\smallskip
\noindent\emph{The inert case.}
Here $m=1$. Choose $t_0,M_0\in A$ of degrees less than
$\deg L$ such that $X^2-t_0X+M_0$ is irreducible modulo
$L$. Take $t=t_0$ and $M=M_0+L^2T$. Then $D=2\deg L+1$
and $L$ remains inert in $E$.

\smallskip
\noindent\emph{Prescribing the height.}
In each case $E/F$ is separable and $C$ is maximal at $L$,
by the Eisenstein condition in the ramified case and
squarefree reduction in the other cases. Set $J=C[1/L]$.
Since $\mathcal O_L=A_L[\alpha]$, we have
\[
 A_L+L^h\mathcal O_L=A_L[L^h\alpha].
\]
For $h>0$ take $\beta=1+L^h\alpha$. For $h=0$ take
$\beta=a+\alpha$ with $a\in A$ chosen so that $\beta$
is a unit at $L$. The forbidden residues for $a$ are the
negatives of the $b$ roots of $f$ in $A/L$. This choice
is possible since $b<Q$ when $h=0$.

Apply Theorem~\ref{thm:inverse} to $(E,J,\beta)$ and
consider the component containing $\mathcal O_L$. The
corresponding ideal is $J\cap\mathcal O_L=C$ and hence
its endomorphism ring is $C$. Since $C^\times=\F_q^\times$,
Lemma~\ref{lem:quadraticstructure} gives the prescribed
volcano.
\end{proof}

\begin{example}
Consider the volcano in Figure~\ref{fig:CGS-volcano}, with
$q=3$, $L=T$, $b=2$, $m=3$ and $h=2$. In the split case
our construction gives
\[
 \alpha^2-\alpha+T^3=0.
\]
The prime of $A[\alpha]$ generated by $T$ and $\alpha$
has ideal class of order three. Taking $J=A[\alpha][1/T]$
and $\beta=1+T^2\alpha$ gives the required height.
Thus the same volcano with $27$ vertices occurs over
$A/P$ for infinitely many $P$.
\end{example}

\section{Closed walks and a prescribed cycle in higher rank}\label{sec:higher}

In rank two, a cyclic $L$-isogeny followed by its dual gives
a closed walk of length two in the unmarked graph. We show
that in odd rank the existence of such a walk at every vertex
bounds the size of the component. For each $r\geq3$ we construct
unmarked components whose craters are directed cycles of
arbitrarily large length. We conclude with an example in
rank three in which an edge leads directly from the crater
to depth two. The $q+1$ ascending edges from a vertex at
depth two correspond to the lines through a point of
$\mathbb P^2(\F_q)$.

\begin{proposition}\label{prop:obstruct}
Let $n\geq1$ be coprime to $r$. The number of vertices in
an unmarked ordinary $L$-isogeny component in which every
vertex lies on a closed directed walk of length $n$ is
bounded in terms of $q$, $L$, $r$ and $n$ alone.
In particular, if $r$ is odd, the sizes of the components
in which every edge has an edge in the opposite direction
are bounded in terms of $q$, $L$ and $r$.
\end{proposition}

\begin{proof}
Let $I$ represent a vertex. A closed walk of length $n$
starting at this vertex is given by inclusions
\[
 I=I_0\subsetneq I_1\subsetneq\cdots\subsetneq I_n=u^{-1}I
\]
with $u\in E^\times$ and $I_i/I_{i-1}\simeq A/L$.
We have $uI\subseteq I$ and $I/uI\simeq u^{-1}I/I$.
Thus $u$ is integral over $A$. Computing the determinant
of multiplication by $u$ on $I$, we obtain
\[
 cL^n=\Nm_{E/F}(u)=\Nm_{F(u)/F}(u)^{[E:F(u)]}
\]
for some $c\in\F_q^\times$. It follows that $[E:F(u)]$
divides both $n$ and $r$. By hypothesis $E=F(u)$.

Write the minimal polynomial of $u$ as
$X^r+a_1X^{r-1}+\cdots+a_r$. The unique place of $E$
above infinity gives $|u|_\infty=|L|^{n/r}$ for every
conjugate of $u$. Since $a_i$ is, up to sign, the $i$-th
elementary symmetric function of these conjugates, we have
\[
 \deg a_i\leq\frac{in\deg L}{r}.
\]
There are only finitely many choices for the $a_i\in A$
and hence for $u$.

For each such $u$, let $\mathfrak f$ be the conductor of
$A[u]$ in $\mathcal O$. Since $\Pic(\mathcal O)$ is finite,
we may scale $I$ so that $J:=\mathcal OI$ belongs to a
fixed finite set of ideal class representatives. Since
$I$ is an $A[u]$-lattice, we have
\[
 \mathfrak fJ=\mathfrak f\mathcal OI\subseteq I\subseteq J.
\]
The quotient $J/\mathfrak fJ$ is finite. Thus there are
only finitely many classes of $I$ for each $u$. Although
$u$ may depend on the vertex, the sum of these bounds
over all possible $u$ gives the asserted uniform bound.
For the last assertion take $n=2$ if the component has
an edge. An isolated vertex satisfies the bound trivially.
\end{proof}

\begin{theorem}\label{thm:onecycle}
Fix $r\geq3$ and a prime $L$ of $A$. Let $m\geq1$ if
$\deg L=1$ and $m\geq r$ otherwise. For every integer
$j\geq0$ there exist ordinary unmarked components of
rank $r$ over $A/P$ for infinitely many $P$ whose crater
is a directed cycle of length $m$ and whose height is
\[
 H=j\binom r2.
\]
In particular, for $j=0$ the entire component is a
directed cycle of length $m$.
\end{theorem}

\begin{proof}
We shall construct a field $E$ in which $L$ has two primes
above it, of residue degrees $1$ and $r-1$. Since $r\geq3$,
only the first prime gives a horizontal edge on the crater,
by Theorem~\ref{thm:layers}. To prescribe the length of
the cycle we construct an order $C=A[\alpha]$ in which
the class of this prime has order $m$. As in the proof
of Theorem~\ref{thm:ranktwoinverse}, we prescribe the norm
of $\alpha$ and use the valuation at infinity to rule out
smaller principal powers.

\smallskip
\noindent\emph{The polynomial.}
Set $n=m\deg L$, $g=\gcd(n,r)$, $e=r/g$ and $b=n/g$.
Thus $n/r=b/e$ in lowest terms. Choose a monic irreducible
polynomial $D(Z)\in\F_q[Z]$ of degree $g$ with
$D(0)=\mu\ne0$. Set
\[
 f(X)=T^nD(X^e/T^b)+\mu(L^m-T^n)
      +\sum_{i=1}^{r-1}c_iX^{r-i}.
\]
Since $eg=r$ and $bg=n$, the polynomial $f$ is monic
of degree $r$ with constant term $\mu L^m$. Fix a monic
irreducible $h\in(A/L)[X]$ of degree $r-1$. Choosing each
$c_i\in A$ of degree less than $\deg L$, we may arrange
that $f(X)\equiv Xh(X)\pmod L$, since each $c_i$ adjusts
one coefficient. Our hypothesis on $m$ gives
\[
 \deg c_i\leq\deg L-1<\frac{n}{r}\leq\frac{in}{r}.
\]
Consequently these corrections do not affect the leading
terms at infinity.

\smallskip
\noindent\emph{The place at infinity.}
Let $\alpha$ be a root of $f$ in an algebraic closure of
$F_\infty$ and normalize the valuation by $v_\infty(T)=-1$.
Since the coefficient of $X^{r-i}$ has degree at most $in/r$,
we have
\[
 v_\infty(\alpha)=-\frac nr=-\frac be.
\]
Indeed, for a smaller valuation the leading term of
$f(\alpha)$ would be the unique term of least valuation.
For a larger valuation the same would hold for the
constant term. In particular, the ramification index of
$F_\infty(\alpha)/F_\infty$ is divisible by $e$.

Denote by $\xi$ the residue of the unit $\alpha^e/T^b$
at infinity. Dividing $f(\alpha)=0$ by $T^n$ and reducing
gives $D(\xi)=0$, since $L^m$ is monic of degree $n$ and
$\deg c_i<in/r$ for every $i$. Since $D$ is irreducible of degree
$g$, the residue degree is at least $g$. It follows that
\[
 r\geq[F_\infty(\alpha):F_\infty]\geq eg=r.
\]
Thus $f$ is irreducible over $F_\infty$ and $E=F(\alpha)$
has degree $r$ with a unique place above infinity. The
reduction $Xh(X)$ is squarefree, so $E/F$ is separable,
$C=A[\alpha]$ is maximal at $L$ and the two primes above
$L$ have residue degrees $1$ and $r-1$.

\smallskip
\noindent\emph{The order of the ideal class.}
Let $\mathfrak l$ be the prime of $C$ generated by $L$
and $\alpha$. It is the only prime above $L$ containing
$\alpha$. Since the norm of $\alpha$ is $(-1)^r\mu L^m$,
we obtain $\alpha C=\mathfrak l^m$.

For $0\ne x=\sum_{i=0}^{r-1}x_i\alpha^i\in C$ we claim
that
\[
 \deg\Nm_{E/F}(x)=\max_{0\leq i<r}\{r\deg x_i+ni\}.
\]
It suffices to check that the terms of largest absolute
value in $x$ do not cancel. If $i$ and $i'$ are two
indices at which the maximum is attained, then
$r\mid n(i-i')$ and hence $e\mid(i-i')$. Let $i_0$ be
the least such index and set $a=\deg x_{i_0}$. Every
other such index is of the form $i_0+ek$ with
$\deg x_{i_0+ek}=a-bk$. On dividing $x$ by
$T^a\alpha^{i_0}$ and taking residues, we obtain a
polynomial in $\xi$ of degree at most $g-1$ whose constant
term is the leading coefficient of $x_{i_0}$. Since $\xi$
has degree $g$ over $\F_q$, this polynomial cannot vanish
at $\xi$. Thus $v_\infty(x)=-a-i_0n/r$. All $r$ conjugates
of $x$ have this valuation, proving the claim.

In particular, if $\deg\Nm_{E/F}(x)<n$, then $x\in A$.
If $\mathfrak l^a=xC$ for $0<a<m$, we would have
$\deg\Nm_{E/F}(x)=a\deg L<n$. This is impossible since
an element of $A$ divisible by $\mathfrak l$ is also
divisible by the other prime above $L$. Thus $[\mathfrak l]$
has order $m$ in $\Pic(C)$.

\smallskip
\noindent\emph{The crater and the height.}
Set $J=C[1/L]$ and $\beta=1+L^j\alpha$. This is a unit
at $L$ even when $j=0$, since $-1$ is not a root of
$Xh(X)$ modulo $L$. By Theorem~\ref{thm:inverse} it
suffices to consider the component containing $\mathcal O_L$.

Denote the other prime above $L$ by $\mathfrak l'$.
Since $LC=\mathfrak l\mathfrak l'$, the fractional ideal
$\mathfrak l^a(\mathfrak l')^{a'}$ is principal if and
only if $m\mid a-a'$. As $C$ is maximal at $L$, these
pairs $(a,a')$ are precisely the valuation vectors of
$C[1/L]^\times$ at $\mathfrak l$ and $\mathfrak l'$.

If $j=0$, then $\mathcal B=\mathcal O_L$. Only the
factor corresponding to $\mathfrak l$ is active. Fixing
the other lattice requires $a'=0$. Thus the crater
vertices are parametrized by $\Z/m\Z$ and the unique
horizontal edge sends $[a]$ to $[a+1]$. The height is zero.

Suppose that $j>0$. The minimal polynomial of $L^j\alpha$
reduces to $X^r$ modulo $L$. It follows that
\[
 \mathcal B/L\mathcal B\simeq(A/L)[X]/(X^r).
\]
Hence $\mathcal B=A_L[L^j\alpha]$ has a single maximal
ideal with residue field $A/L$ and both primes of
$\mathcal O_L$ occur in $\mathcal O_+$. The quotient of
$\Z^2$ by the valuation vectors of $C[1/L]^\times$ is
identified with $\Z/m\Z$ by sending $(a,a')$ to $[a-a']$.
Again only $\mathfrak l$ gives a horizontal edge, which
acts by addition of one. Thus the crater is a directed
cycle of length $m$.

Finally, since $C$ is maximal at $L$, we have
\[
 \begin{aligned}
 \mathcal O_L&=\bigoplus_{i=0}^{r-1}A_L\alpha^i\\
 \mathcal B&=\bigoplus_{i=0}^{r-1}L^{ij}A_L\alpha^i.
 \end{aligned}
\]
By Theorem~\ref{thm:layers} the height is
\[
 H=\len_{A_L}(\mathcal O_L/\mathcal B)
   =\sum_{i=0}^{r-1}ij=j\binom r2.\qedhere
\]
\end{proof}

In Example~\ref{ex:jump} every edge from the crater goes
to depth two. Since $J=\mathcal O[1/L]$, its stabilizer
contains $\F_{q^3}^\times$. This group acts transitively
on the one-dimensional $\F_q$-subspaces of $\F_{q^3}$.
Hence all $q^2+q+1$ edges have the same target. We retain
$E$ and $\mathcal B$ and choose $J$ so that these targets
are distinct.

Let $V=\F_{q^3}$, viewed as a three-dimensional vector space
over $\F_q$. Recall that the points of $\mathbb P^2(\F_q)$
are the one-dimensional subspaces $U$ of $V$ and its lines
are the two-dimensional subspaces $W$ of $V$. A point $U$
lies on a line $W$ if $U\subseteq W$.

Fix $\omega\in\F_{q^3}\setminus\F_q$. To each point $U$
we associate the line
\[
 W_U:=U+\omega U.
\]
Since $\F_q[\omega]=\F_{q^3}$, multiplication by $\omega$
preserves no nonzero proper subspace of $V$. Hence $W_U$
has dimension two. Conversely, given a line $W$, the
distinct planes $W$ and $\omega^{-1}W$ intersect in the
unique point $U$ with $W_U=W$. Thus $U\mapsto W_U$ is a
bijection between the points and the lines of $\mathbb P^2(\F_q)$.

\begin{theorem}\label{thm:plane}
Let $L$ be a linear prime of $A$. For infinitely many
primes $P$ there is an unmarked ordinary $L$-isogeny
component of rank three over $A/P$ of height three
described as follows.
\begin{enumerate}
 \item The crater consists of a single vertex $o$.
 The vertices of depth one are the lines of
 $\mathbb P^2(\F_q)$ and those of depth two are its points.
 There is an edge from $o$ to every point and an edge
 from every line to $o$.
 \item There is an edge from a point $U$ to a line $W$
 if and only if $U\subseteq W$.
 \item For each point $U$, there are $q$ further vertices
 on the floor. For each such vertex $v$ there is an edge
 from $W_U$ to $v$ and an edge from $v$ to $U$.
\end{enumerate}
These are all the edges and each has multiplicity one.
The component has period three.
\end{theorem}

For any point $U$ and any of the $q$ floor vertices $v$
associated to it, the following two directed triangles have the
edge from $U$ to $W_U$ in common.
\begin{center}
\begin{tikzpicture}[>=Stealth,
 every node/.style={circle,draw,minimum size=8mm,inner sep=1pt}]
 \node (o) at (0,1.25) {$o$};
 \node (u) at (1.65,0) {$U$};
 \node (w) at (-1.65,0) {$W_U$};
 \node (v) at (0,-1.25) {$v$};
 \draw[->] (o) -- (u);
 \draw[->] (u) -- (w);
 \draw[->] (w) -- (o);
 \draw[->] (w) -- (v);
 \draw[->] (v) -- (u);
\end{tikzpicture}
\end{center}
The other $q$ lines through $U$ also receive an edge from $U$.

\begin{proof}
Let $E=\F_{q^3}(T)$ and $\mathcal O=\F_{q^3}[T]$. Choose
a linear prime $D\ne L$ and set
\[
 \begin{aligned}
 J&:=A[1/L]+D\mathcal O[1/L]\\
 \mathcal B&:=A_L[1+L\omega]=A_L[L\omega].
 \end{aligned}
\]
If $aJ=J$, then $a\mathcal O[1/L]=\mathcal O[1/L]$
since $\mathcal O[1/L]J=\mathcal O[1/L]$. Thus $a=cL^n$
with $c\in\F_{q^3}^\times$ and $n\in\Z$. The image of
$J$ modulo $D$ is $\F_q$ and the image of $L$ belongs
to $\F_q^\times$. Reducing modulo $D$, we find that
$aJ=J$ if and only if $c\in\F_q^\times$. Hence
\[
 \Delta=\F_q^\times\langle L\rangle.
\]
Set $O:=\mathcal O_L=V[[L]]$. Multiplying a lattice by
a power of $L$, we obtain a representative $Y$ such that
$OY=O$. This representative is unique since the remaining
scalars in $\F_q^\times$ fix $Y$.

By Example~\ref{ex:jump}, we have $L^2O\subseteq\mathcal B$.
Consequently $L^2O=L^2OY\subseteq Y\subseteq O$.
A class modulo $L^2O$ is uniquely written as $x+Ly$ with
$x,y\in V$. Denote by $U$ the image of $Y$ modulo $L$ and set
\[
 W:=\{y\in V\mid Ly\in Y\}.
\]
The condition $OY=O$ is equivalent to $U\ne0$. If
$x+Ly\in Y$, then multiplication by $L$ and $L\omega$
shows that $Lx$ and $L\omega x$ belong to $Y$ modulo
$L^2O$. Thus
\[
 U+\omega U\subseteq W.
\]
Conversely, this inclusion ensures stability under $L$
and $L\omega$ for an $\F_q$-subspace of $O/L^2O$ with
the given $U$ and $W$.

The reduction map $Y/L^2O\to U$ has kernel $LW$ modulo
$L^2O$. Since $O/L^2O$ has dimension six over $\F_q$,
the depth of $Y$ is
\[
 d(Y)=6-\dim_{\F_q}U-\dim_{\F_q}W.
\]
There are two possibilities.
\begin{enumerate}
 \item If $W=V$, then $LO\subseteq Y$ and $Y=U+LO$.
 According as $\dim_{\F_q}U$ is $3$, $2$ or $1$, we
 obtain the crater vertex, a projective line or a
 projective point, respectively.

 \item If $W\ne V$, the inclusion $U+\omega U\subseteq W$
 forces $\dim_{\F_q}U=1$ and $W=W_U$. For each $x\in U$
 choose $y\in V$ such that $x+Ly\in Y$. The class of $y$
 modulo $W_U$ is independent of the choice of lift and
 defines an $\F_q$-linear map $\eta:U\to V/W_U$. Conversely,
 each such map determines the lattice
 \[
  Y_\eta=\{x+Ly\mid x\in U\text{ and }y\in V
                \text{ with }y+W_U=\eta(x)\}+L^2O.
 \]
 Both $U$ and $V/W_U$ have dimension one. Thus there are
 precisely $q$ choices for $\eta$, each giving a vertex
 of depth three.
\end{enumerate}

It remains to determine the edges. The unique prime above
$L$ has residue degree three and ramification index one.
By \eqref{eq:jump}, an edge either decreases the depth by
one or increases it by two.

An ascending edge is an inclusion of index $q$ between
the representatives just described. The inclusions
\[
 U+LO\subseteq W+LO\subseteq O
\]
give all the edges from a point to a line containing it
and from a line to the crater. Each $Y_\eta$ is contained
in the unique point lattice $U+LO$ and has index $q$ in it.

For an edge increasing the depth by two, the target
lattice before normalization is $L^{-1}Z$, where $OZ=O$.
Thus the edge from $Y$ to the class of $Z$ is equivalent
to the inclusion $LY\subseteq Z$ of index $q$. For $Y=O$
these are precisely the inclusions $LO\subseteq U+LO$,
one for each point $U$. For $Y=W+LO$ we have
\[
 LY=LW+L^2O.
\]
This is contained in $Y_\eta$ if and only if $W=W_U$,
and the index is then $q$. Every choice of $\eta$ occurs.
In each case the source and target determine the inclusion
uniquely, proving the assertion on multiplicities.

Every edge changes the depth by $-1$ modulo three.
Consequently the length of every closed directed walk is
divisible by three. The walk from $o$ to a point $U$,
then to a line containing $U$ and back to $o$ has length
three. Thus the period is three. The assertion now follows
from Theorem~\ref{thm:inverse}.
\end{proof}

For $q=2$ the two intermediate levels consist of the seven
lines and the seven points of the Fano plane. There are
two floor vertices for each point. Thus the four levels
have $1$, $7$, $7$ and $14$ vertices respectively, giving
a component with $29$ vertices.

\section{Recognizing a finite graph}\label{sec:recognition}

In this section we prove Theorem~\ref{main:B}. Given only the
adjacency matrix of a directed multigraph $G$, we wish to
decide whether $G$ occurs as an ordinary $L$-isogeny component.
If $G$ has $V$ vertices, then any such component has height
at most $V-1$ and at most $V$ vertices on its crater. We use
these two bounds to construct a finite list of graphs on $V$
vertices. It then suffices to compare their adjacency matrices
with that of $G$ up to a relabelling of the vertices.

\begin{theorem}\label{thm:recognition}
Fix $q$, a prime $L$ of $A$ and an integer $r\geq 2$.
Consider the unmarked graph or fix one of the three types
of level structure and a level $N$ coprime to $L$.
Given a finite directed multigraph $G$, one can determine
in finitely many steps whether $G$ is isomorphic to a
connected component of an ordinary $L$-isogeny graph of
rank $r$ over a finite $A$-field. If so, $G$ occurs as an
entire component over $A/P$ for infinitely many primes $P$.
\end{theorem}

By Proposition~\ref{prop:forward} and Theorem~\ref{thm:inverse},
it suffices to determine whether $G$ is an $L$-volcano
as in Definition~\ref{def:volcano}. In the unmarked case
we set $N=1$ throughout this section. Let $V$ denote the
number of vertices of $G$. We may assume that $V>0$ and
that $G$ is strongly connected, by Theorem~\ref{thm:main}.
If $G$ has no edges, it consists of a single vertex.
To realize this vertex, choose a monic polynomial of degree
$r$ over $F$ having irreducible reduction at both $L$ and
infinity. Indeed, lift an irreducible polynomial of degree $r$
over each residue field and apply weak approximation to
the coefficients.
The field $E$ obtained by adjoining a root has a unique
place above infinity and $L$ is inert in $E$. Taking
$\beta$ to be the image of the root at $L$, we have
$A_L[\beta]/LA_L[\beta]\simeq\F_{Q^r}$. Thus there are
no active factors and every vertex is isolated, for any
choice of $J$ and $s$.

Suppose that $G$ has an edge. If $G$ occurs, a closed
directed walk of positive length
$j$ gives an element $u\in E^\times$ for which $[E:F(u)]$
divides both $r$ and $j$ (see the proof of
Proposition~\ref{prop:obstruct}). If $(r,j)=1$, then $E=F(u)$.
Since we impose no condition on the period of $G$, such
a walk need not exist. For a component with fixed $J$,
$M_-$ and $s$, set
\[
 \Gamma:=\Delta_s
 =\{x\in E^\times\mid xJ=J\text{ and }xM_-=M_-
                          \text{ and }xs=s\}.
\]
We shall first give a finite list of possibilities for
$\Gamma$ and the field $K:=F(\Gamma)$. The field $K$ may
be a proper subfield of $E$. To determine the vertices
and edges it suffices to know how $\Gamma$ acts on the
$\mathcal B_+$-lattices in $E_+$. We shall compute this
action using finite quotients of local rings and show
that the resulting data arise from a presentation.
No bound on $\deg P$ is required.

Suppose first that $G$ is realized by a presentation.
Retain the notation of Section~\ref{sec:model} and set
$\nu(x):=(v_w(x))_{w\in S}$ for $x\in E^\times$.
Every element of $\Gamma$ is a unit at all finite primes
outside $S$, since it preserves $J$ and $M_-$. By
Theorem~\ref{thm:layers} the number of vertices on the
crater is $[\Z^S:\nu(\Gamma)]$. In particular
\[
 [\Z^S:\nu(\Gamma)]\leq V.
\]
Choose a basis of $\nu(\Gamma)$ in Hermite normal form.
The product of its positive diagonal entries is the index
and the remaining entries may be chosen nonnegative and
smaller than the corresponding diagonal entries. Thus all
coordinates lie between $0$ and $V$.

Lift this basis to $\Gamma$. An element of the kernel of
$\nu$ in $\Gamma$ has neither zeros nor poles at the finite
places. Its divisor is supported at the unique place
above infinity and has degree zero. Thus the element is
constant. In particular the kernel is cyclic. Adjoining a
generator of the kernel to the lifts gives at most
$\#S+1\leq r+1$ generators of $\Gamma$.

Each generator $u$ so obtained is integral over $A$. Since
$\sum_{w\in S}f_w\leq r$, we have
\[
 \deg\Nm_{E/F}(u)
 =(\deg L)\sum_{w\in S}f_wv_w(u)\leq rV\deg L.
\]
Since $E$ has a unique place above infinity, all conjugates
of $u$ have the same absolute value there. Normalizing
$|T|_\infty=q$, we obtain
$|u|_\infty^r=|\Nm_{E/F}(u)|_\infty$ and hence
$|u|_\infty\leq q^{V\deg L}$. Write the minimal polynomial
of $u$ as $X^b+c_1X^{b-1}+\cdots+c_b$. Taking elementary
symmetric functions gives
\[
 c_i\in A\quad\text{and}\quad \deg c_i\leq iV\deg L
 \quad\text{if }c_i\ne0.
\]
There are finitely many such separable polynomials of degree
$b\leq r$. In a common splitting field take all tuples of at
most $r+1$ nonzero roots. For each tuple let $\Gamma$ be the
multiplicative group it generates and set $K:=F(\Gamma)$.
Retain only those $K$ with one place above infinity and
$[K:F]\mid r$. Set $D:=r/[K:F]$.

We next determine which primes of $K$ lie below $S$. For
$w\in S$, the group $\nu(\Gamma)$ contains a positive
multiple of the standard basis vector corresponding to $w$. Thus
there is an element $x\in\Gamma$
whose only finite zero is $w$. If $v$ is the restriction
of $w$ to $K$, then $x\in K$ vanishes at every prime of
$E$ above $v$. It follows that $w$ is the unique prime above
$v$. In particular $[E_w:K_v]=D$. The restrictions of the
primes in $S$ are therefore distinct and form precisely
the set $S_0$ of finite primes of $K$ at which some generator
of $\Gamma$ has nonzero valuation.

For each candidate, require that $S_0$ be nonempty, that
every $v\in S_0$ divide $L$ and that the valuation vectors
of the generators at $S_0$ have rank $\#S_0$. Denote by
$\nu_v$ the normalized valuation at a prime $v$ of $K$.
Set
\[
 \mathcal U_0:=\{x\in K^\times\mid \nu_v(x)=0
       \text{ at every finite }v\notin S_0\}.
\]
The quotient $\mathcal U_0/\Gamma$ is finite, since the
valuation image of $\Gamma$ has full rank and the kernel
on $\mathcal U_0$ consists of constant units.

We explain how to find representatives for this quotient.
Choose representatives in $\Z^{S_0}$ modulo the valuation
image of $\Gamma$. For each such vector $(m_v)_{v\in S_0}$
there is at most one integer $m$ for which the divisor
\[
 \sum_{v\in S_0}m_v v+m\infty_K
\]
has degree zero. Here $\infty_K$ denotes the unique place
above infinity. A divisor of degree zero is principal if
and only if its Riemann--Roch space is nonzero. In fact, the
inverse of any nonzero element of this space has the
prescribed divisor. These spaces can be computed by the
methods of Hess \cite{Hess}. For each principal divisor
in this list, take one such inverse and its nonzero constant
multiples. To test membership in $\Gamma$, first check
whether the valuation vector is an integral combination of
those of the generators. If so, choose such a combination.
Dividing by the corresponding product
leaves a constant. The constants in $\Gamma$ are generated
by the products obtained from a basis of the integral
relations among the valuation vectors. This gives a finite
test for membership.

Let $\mathcal O_K$ denote the integral closure of $A$ in $K$.
Choose a $K$-basis of $E$ to identify $E$ with $K^D$.
Since $\Gamma$ preserves $J$, the latter is a lattice in
$K^D$ over the order
\[
 R_0:=A[1/L][\Gamma]\subseteq\mathcal O_K[1/L].
\]
Indeed, the generators and their inverses are integral away
from $L$ and they generate $K$ over $F$. At $L$ set
\[
 K_-:=\prod_{\substack{v\mid L\\v\notin S_0}}K_v.
\]
The factors above $S_0$ account for all of $E_+$. Thus
$E_-$ is free of rank $D$ over $K_-$ and $M_-$ is a lattice
in $K_-^D$ over the order $R_-$ generated by the image of
$\Gamma$ over $A_L$. This is a full order since the
$F$-span of $\Gamma$ is $K$. If every prime above $L$
belongs to $S_0$, we omit $K_-$ and all conditions on $M_-$.

We give finite lists for $J$ and $M_-$ up to changes of
basis over $K$ and $K_-$ respectively. Let $R'$ be either
of the above orders, $B'$ its normalization and
$\mathfrak f':=(R':B')$ its conductor. If $M$ is an
$R'$-lattice and $X=B'M$, then
\[
 \mathfrak f'X=\mathfrak f'M\subseteq M\subseteq X.
\]
For $R_-$ the ring $B'$ is a product of discrete valuation
rings, so we may take $X=(B')^D$. For $R_0$ we have
$B'=\mathcal O_K[1/L]$. By the structure theorem for
finitely generated torsion-free modules over a Dedekind
domain, we may take
\[
 X=(B')^{D-1}\oplus\mathfrak a
\]
where $\mathfrak a$ runs through representatives of the
ideal classes of $B'$. In both cases an isomorphism of
the $B'$-modules extends to a linear change of basis.

To obtain a finite list of such $\mathfrak a$, recall
that every ideal class of $\mathcal O_K[1/L]$ comes from
$\mathcal O_K$. Given a divisor
representing an affine class, add a multiple of $\infty_K$
so that its degree lies in the interval
$[g_K,g_K+\deg(\infty_K))$, where $g_K$ is the genus of
$K$ and degrees are taken over its constant field.
By Riemann--Roch it is linearly equivalent to an effective
divisor. Deleting the part at infinity gives an effective
representative of the affine class of bounded degree.
There are only finitely many such divisors. For each $X$
it now suffices to list the $R'$-submodules of
$X/\mathfrak f'X$ whose inverse images generate $X$ over
$B'$. This quotient is finite.

For each pair $J,M_-$ so obtained, let $s$ run through
the markings of the prescribed type on $J/NJ$. In the unmarked case we
omit the condition on $s$. The changes of basis above
commute with multiplication by elements of $K$ and the
marking is transported along with $J$. Require that
\begin{equation}\label{eq:recognitionunits}
 \{x\in\mathcal U_0\mid xJ=J\text{ and }xM_-=M_-
                  \text{ and }xs=s\}=\Gamma.
\end{equation}
It suffices to check that the generators of $\Gamma$ fix
the data and that no representative of a nontrivial coset
in $\mathcal U_0/\Gamma$ does so. This tests the stabilizer
inside $K^\times$. We shall deal with scalars outside
$K^\times$ at the end of the proof.

We must decide whether $M_-$ can be made stable under
an order $A_L[b]$ all of whose factors are inactive.
The algebra $E_-$ in which this order is to lie is still
unknown. Consider the ring
\[
 \mathcal D:=\{b\in\End_{K_-}(K_-^D)\mid bM_-\subseteq M_-\}.
\]
This is a full $A_L$-lattice in $\End_{K_-}(K_-^D)$.
Indeed, in an $A_L$-basis of $M_-$ it consists of the
integral matrices commuting with the action of $K_-$.
It suffices to impose commutation with the elements of an
$F_L$-basis of $K_-$. Clearing denominators gives a finite
system of homogeneous linear equations over $A_L$, whose
kernel is $\mathcal D$.

We claim that it suffices to find an element of the finite
ring $\mathcal D/L\mathcal D$ whose characteristic polynomial
on $M_-/LM_-$ has no linear factor over $A/L$. To see the
necessity, take $b$ to be multiplication by the projection
of $\beta$ to $E_-$. Since $F_L[b]=E_-$, its characteristic
polynomial $\chi_b$ on $E_-$ is also its minimal polynomial.
Thus
\[
 A_L[b]/LA_L[b]\simeq (A/L)[X]/(\overline{\chi}_b).
\]
The linear factors of $\overline{\chi}_b$ correspond
precisely to maximal ideals with residue field $A/L$.

Conversely, suppose that such a residue class exists.
We may choose a lift $b$ with separable characteristic
polynomial over $F_L$. Indeed, its discriminant is a
polynomial in the coordinates of $b$ on the $F_L$-vector
space $\End_{K_-}(K_-^D)$. Over an algebraic closure this
space is a product of matrix algebras acting on the
corresponding direct sum, since $K_-/F_L$ is separable.
Choosing diagonal matrices with all diagonal entries
distinct, even in different factors, shows that the
discriminant polynomial is nonzero. It cannot vanish on an
entire coset of $L\mathcal D$, since in a basis of
$\mathcal D$ this coset is a product of infinite subsets
of $F_L$.

Let $m=\dim_{F_L}K_-^D$. The $m$ distinct eigenvalues of
$b$ show that its minimal polynomial has degree $m$.
Consequently $E_-:=F_L[b]$ is a product of separable fields
of total degree $m$. In an eigenbasis the matrices commuting
with $b$ are diagonal. Thus the centralizer of $b$ over
$F_L$ has dimension $m$ and equals $F_L[b]$. In particular
it contains $K_-$. Each field factor of $E_-$ acts on a
nonzero summand of $K_-^D$, and the equality of dimensions
forces each summand to have rank one over that field.
We may therefore identify $K_-^D$ with $E_-$ as an
$E_-$-module. Under this identification $M_-$ is stable
under $A_L[b]$. Since $X$ does not divide
$\overline{\chi}_b$, the determinant of $b$ is a unit,
so $b$ is a unit of $A_L[b]$. This proves the claim.

At each $v\in S_0$ we require a field $E_w$ of degree
$D$ over $K_v$. Theorem~\ref{thm:layers} gives the bound
\[
 \len_{A_L}(\mathcal O_+/\mathcal B_+)\leq V-1
\]
since each depth from zero to the height occurs. A module
of length at most $V-1$ over $A_L$ is annihilated by
$L^{V-1}$. Thus
\begin{equation}\label{eq:recognitionorder}
 L^{V-1}\mathcal O_+\subseteq\mathcal B_+\subseteq\mathcal O_+.
\end{equation}
We shall see that reduction modulo $L^{V+1}\mathcal O_+$
suffices to recover the graph. This allows us to work
without a bound on the discriminants of the extensions
$E_w/K_v$.

Let $z_v$ be a uniformizer of $K_v$ and $\kappa(v)$ its
residue field. For each factorization $D=e_w f'_w$
into positive integers choose a finite field extension
$k_w/\kappa(v)$ of degree $f'_w$. In equal characteristic
the possible inclusions of complete fields take the form
\[
 \begin{aligned}
 K_v&=\kappa(v)((z_v))\\
 E_w&=k_w((\varpi_w))\\
 z_v&=\varpi_w^{e_w}a_w(\varpi_w)
 \end{aligned}
\]
where $a_w\in k_w[[\varpi_w]]^\times$. Indeed, expanding
$z_v$ in a uniformizer $\varpi_w$ gives this expression
with $e_w$ equal to the ramification index. Conversely,
any such substitution gives degree $D$. To see this,
choose a basis of $k_w$ over $\kappa(v)$ and multiply its
elements by $1,\varpi_w,\ldots,\varpi_w^{e_w-1}$. The
resulting elements form a basis modulo $z_v$ since
$(z_v)=(\varpi_w^{e_w})$. Successive reduction modulo
$z_v$ and completeness give a spanning set over
$\kappa(v)[[z_v]]$. Reducing a relation after dividing out
the largest common power of $z_v$ proves independence.

Every finite initial segment of $a_w$ with nonzero constant
term can be extended so that $E_w/K_v$ is separable.
Indeed, choose $j$ larger than the prescribed exponents
with $p\nmid(e_w+j)$ and give $\varpi_w^j$ a nonzero
coefficient in $a_w$. The exponent $e_w+j$ in $z_v$ is
then prime to $p$, so $z_v\notin E_w^p$. Since
$K_v^{1/p}=K_v(z_v^{1/p})$ has degree $p$ over $K_v$ and
$[E_w(z_v^{1/p}):E_w]=p$, the fields $E_w$ and $K_v^{1/p}$
are linearly disjoint over $K_v$. This is the separability
criterion in characteristic $p$.

Index the chosen factors by $S$, with one $w$ for each
$v\in S_0$. For $x\in K^\times$ we have
$v_w(x)=e_w\nu_v(x)$. Thus $\Lambda:=\nu(\Gamma)$ is
determined by the $e_w$. Discard the choice if
$[\Z^S:\Lambda]>V$. Set $b_w:=e_w\nu_v(L)$ and
$\mathcal O_w:=k_w[[\varpi_w]]$. In each factor we have
\[
 \mathcal O_w/L^{V+1}\mathcal O_w
   = k_w[[\varpi_w]]/(\varpi_w^{b_w(V+1)}).
\]
For each $v$ we list the residue field embeddings
$\kappa(v)\hookrightarrow k_w$ and the units $a_w$ modulo $\varpi_w^{b_w(V+1)}$. These
determine the image of $A_L$ in the displayed ring. They
also determine the unit part of each $x\in K^\times$ to
the same precision. In fact, writing $x=z_v^j u$ with
$u\in\kappa(v)[[z_v]]^\times$, we have
\[
 \varpi_w^{-v_w(x)}x=a_w^j u(\varpi_w^{e_w}a_w).
\]
We use this formula for $L$ and for the generators of
$\Gamma$. The unit part of any product or inverse is then
known by multiplication or inversion in the finite ring.

Set $\mathcal O_+:=\prod_{w\in S}\mathcal O_w$. In the
finite ring $\mathcal O_+/L^{V+1}\mathcal O_+$ list the
subrings containing the images of $A_L$ and
$L^{V-1}\mathcal O_+$. Denote their inverse images in
$\mathcal O_+$ by $\mathcal B_+$ and retain those of
colength at most $V-1$. We require an element
$\beta_+\in\mathcal B_+$ satisfying the following conditions.
\begin{enumerate}
 \item The powers of $\beta_+$ starting with $1$ span
 $\mathcal B_+/L\mathcal B_+$ over $A/L$.
 \item The characteristic polynomial of $\beta_+$ on
 $\mathcal O_+/L\mathcal O_+$ splits into linear factors
 over $A/L$ and has nonzero constant term.
\end{enumerate}
Both conditions can be checked by reduction since
$L^V\mathcal O_+\subseteq L\mathcal B_+$. By Nakayama's
lemma the first condition gives $A_L[\beta_+]=\mathcal B_+$
for any lift of a successful choice. As in the inactive
case, the second condition then says precisely that
$\beta_+$ is a unit and every local factor is active.
If the inactive part is present, the characteristic
polynomials of $\beta_+$ and $b$ are relatively prime
modulo $L$. Their resultant is a unit in $A_L$, so the
Chinese remainder theorem gives
\[
 A_L[\beta_+\oplus b]=\mathcal B_+\times A_L[b].
\]
Thus the two orders can be generated simultaneously by
a single unit $\beta$.

For each choice retained above we now form the graph of
$\mathcal B_+$-lattices up to multiplication by $\Gamma$.
Write $\varpi^n=(\varpi_w^{n_w})_{w\in S}$ and choose one
representative $n$ of each class in $\Z^S/\Lambda$.
As in Section~\ref{sec:model}, the vertices above the
corresponding crater vertex are represented by
$\varpi^{-n}Y$, where $Y$ is a $\mathcal B_+$-lattice
with $\mathcal O_+Y=\mathcal O_+$. By
\eqref{eq:recognitionorder} we have
\[
 L^{V-1}\mathcal O_+=L^{V-1}\mathcal O_+Y
 \subseteq Y\subseteq\mathcal O_+.
\]
We can therefore list all such $Y$ by reduction. For fixed
$n$ take one representative of each orbit under
$U:=\ker(\nu|_\Gamma)$. Indeed, two lattices $\varpi^{-n}Y_1$ and $\varpi^{-n}Y_2$
with the same $n$ represent the same vertex precisely when
$Y_2=\gamma Y_1$ for some $\gamma\in\Gamma$ with all
valuations zero. The relations among the valuation vectors
give generators of $U$, and the unit parts computed above
determine their action.

To find the edges from $\varpi^{-n}Y$, we must list the
$\mathcal B_+$-lattices $Y'$ with
$Y\subseteq Y'\subseteq L^{-1}Y$ and $[Y':Y]=Q$.
To work entirely in $\mathcal O_+$, set $Z:=LY'$.
The choices for $Z/LY$ are exactly the
$\mathcal B_+$-stable lines in $Y/LY$. Since
$L^V\mathcal O_+\subseteq LY$, all these choices are
determined by our finite quotients.

Write $\mathcal O_+Z=\varpi^m\mathcal O_+$. We have
$L\mathcal O_+\subseteq\mathcal O_+Z\subseteq\mathcal O_+$,
so that $0\leq m_w\leq b_w$. In particular $m_w$ can be
read off as the least valuation of a nonzero coordinate
in the projection of $Z$ modulo $\varpi_w^{b_w(V+1)}$.
Set $t_w:=b_w-m_w$. It follows that
\[
 \mathcal O_+Y'=L^{-1}\mathcal O_+Z
               =\varpi^{-t}\mathcal O_+.
\]
Thus the target $\varpi^{-n}Y'$ lies above the class of
$n+t$. Let $n'$ represent this class. Solving an integral
linear system gives $\gamma\in\Gamma$ with
$\nu(\gamma)=n+t-n'$. Write
$\gamma^\circ:=\varpi^{-\nu(\gamma)}\gamma$ and
$L^\circ:=(\varpi_w^{-b_w}L)_{w\in S}$. Then
\[
 \gamma\varpi^{-n}Y'
 =\varpi^{-n'}\gamma^\circ\varpi^tY'
 =\varpi^{-n'}\gamma^\circ(L^\circ)^{-1}\varpi^{-m}Z.
\]
Both unit factors are known. Division by $\varpi_w^{m_w}$
loses at most $b_w$ powers of $\varpi_w$, so the last
lattice after removing $\varpi^{-n'}$ is known modulo
$L^V\mathcal O_+$. Since the normalized lattice contains
$L^{V-1}\mathcal O_+$, this determines it and hence its
$U$-orbit.
A different choice of $\gamma$ changes the lattice by an
element of $U$.

Count one edge for each line, even when distinct lines give
the same target. This determines the adjacency matrix of
each graph on our finite list. The test succeeds if one of
these matrices is obtained from the adjacency matrix of $G$
by applying the same permutation to the rows and columns.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:recognition}]
If $G$ occurs, the preceding arguments show that the data
of its presentation occur in our lists up to the indicated
changes of basis and reductions. Conversely, suppose that
one of the graphs obtained above is isomorphic to $G$.
We first construct $E$ with the prescribed completions.
We then choose $J$ so that the full group $\Delta_s$ is
precisely $\Gamma$. This last condition is needed since a
larger group may identify distinct vertices of $G$.

For $v\in S_0$ choose a separable extension of the prescribed
form by completing the power series $a_w$. At the other
primes above $L$ use the factors of the algebra $E_-$
constructed above. At $\infty_K$ prescribe the unramified
field extension of degree $D$. Each prescribed algebra over
$K_v$ is a product of separable fields of total degree
$D$. It is defined by a monic separable polynomial of degree
$D$, since the primitive elements of the factors may be
translated by elements of the infinite field $K_v$ so that
their minimal polynomials are distinct.

By weak approximation choose a monic polynomial over $K$
of degree $D$ whose coefficients are sufficiently close to
the prescribed ones at all these places. To see that the
local algebras are unchanged, apply Hensel's lemma to find
a root of the new polynomial arbitrarily close to each old
root in the field generated by that root. By Krasner's lemma
the new root generates the same field. Taking disjoint
neighbourhoods of the old roots preserves the distinct
factors and their degrees. The polynomial is irreducible
at $\infty_K$ and hence over $K$. It therefore defines a
separable extension $E/F$ of degree $r$ with a unique place
above infinity.

Use a $K$-linear isomorphism $K^D\simeq E$ to transport
$J$ and $s$ to $E$. We may identify $M_-$ with its image
in $E_-$ independently, since $J$ is specified away from
$L$. As each identification respects multiplication by
$K$, we have $\Gamma\subseteq\Delta_s$. Every element of
$\Delta_s$ is a unit at all finite primes outside $S$.
Consequently \eqref{eq:recognitionunits} gives
\[
 \Delta_s\cap K^\times=\Gamma.
\]
We exclude the remaining scalars by changing $J$ at a
single prime away from $LN$.

Let $\mathcal U_E$ consist of the elements of $E^\times$
that are units at all finite primes outside $S$. The group
$\mathcal U_E/\Gamma$ is finite, since $\nu(\Gamma)$ has
finite index in $\Z^S$ and the kernel of $\nu$ on
$\mathcal U_E$ consists of constant units. Choose one
representative $x_i$ of each coset outside $K^\times$.
If there are no such cosets, $\Delta_s=\Gamma$. Otherwise,
extend $1$ to a $K$-basis of $E$. In the expansion of
each $x_i$, at least one coefficient other than the first
is nonzero. Outside finitely many primes this coefficient
is a unit and the chosen basis is an integral basis over
$\mathcal O_K$ locally. Also $J_\lambda=\mathcal O_\lambda$
for almost all primes $\lambda$ of $A$. We may therefore
choose $\lambda\nmid LN$ such that $J_\lambda=\mathcal O_\lambda$
and none of the $x_i$ belongs to
\[
 C_\lambda:=(\mathcal O_K\otimes_A A_\lambda)
                     +\lambda\mathcal O_\lambda.
\]
Indeed, modulo $\lambda$ every element of this order has
only its first coordinate possibly nonzero.

Replace $J$ by the inverse image of
$C_\lambda/\lambda\mathcal O_\lambda$ under the map
$J\to J/\lambda J\simeq\mathcal O_\lambda/\lambda\mathcal O_\lambda$.
This replaces $J_\lambda$ by $C_\lambda$ and leaves every
other completion unchanged. In particular the new lattice
has the same reduction modulo $N$ and we retain the
marking $s$. Every element of $\mathcal U_0$ preserves
both $\mathcal O_\lambda$ and $C_\lambda$, so the stabilizer
inside $K^\times$ remains $\Gamma$. On the other hand,
$x_iC_\lambda\ne C_\lambda$ since $1\in C_\lambda$ and
$x_i\notin C_\lambda$. As $\Gamma$ preserves $C_\lambda$,
this excludes the entire coset of $x_i$. Thus the new
stabilizer is exactly $\Gamma$.

The resulting presentation has the prescribed active order
and the action of $\Gamma$ used to determine the edges.
Its component is therefore isomorphic to $G$. The assertion
for infinitely many primes $P$ follows from
Theorem~\ref{thm:inverse}.
\end{proof}

\section{Examples}\label{sec:examples}

We give four examples to illustrate how the choice of a level
structure affects the number and size of the connected components.
In Example~\ref{ex:heightone}, marking a cyclic submodule
gives five components with four vertices each. Marking a
generator gives five components with twelve vertices each.
We also study the action of Frobenius on the marked vertices
and on the components.

Fix an unmarked vertex $[I]$ and set $D=D(I)$. Let $X$ be the
component of $[I]$. The vertices above $[I]$ and the components
above $X$ are
parametrized, respectively, by
\[
 (I:I)^\times\backslash\mathcal S(I/NI)
 \quad\text{and}\quad U_D\backslash\mathcal S(I/NI).
\]
In both cases Frobenius acts by multiplication by $\pi$
(see Proposition~\ref{prop:ideals} and Theorem~\ref{thm:main}).
Thus two markings can give distinct vertices in the same
component. We shall compute both orbit spaces in the examples
below.

In the first three examples $P=T$ and we set $u:=\tau$.
Since the coefficient of $u$ in $\phi_T$ is nonzero, $\phi$
is ordinary. The following table gives the total numbers of
vertices and components above the indicated unmarked component.
The period is that of any one component. The last two columns
give the lengths of the Frobenius orbits.

\begin{center}
\small
\begin{tabular}{clrrrrr}
\toprule
& & \multicolumn{2}{c}{Number of} & & \multicolumn{2}{c}{Frobenius orbit length}\\
\cmidrule(lr){3-4}\cmidrule(lr){6-7}
Example & Level & Vertices & Components & Period & Vertices & Components\\
\midrule
\ref{ex:heightone} & $\Gamma_0(N)$ & $20$ & $5$ & $2$ & $5$ & $5$\\
 & $\Gamma_1(N)$ & $60$ & $5$ & $6$ & $5$ & $5$\\
 & $\Gamma(N)$ & $720$ & $60$ & $6$ & $5$ & $5$\\
\midrule
\ref{ex:threekernels} & $\Gamma_0(N)$ & $31$ & $1$ & $1$ & $31$ & $1$\\
 & $\Gamma_1(N)$ & $31$ & $1$ & $1$ & $31$ & $1$\\
 & $\Gamma(N)$ & $372\,000$ & $12\,000$ & $1$ & $31$ & $1$\\
\midrule
\ref{ex:repeatedprime} & $\Gamma_0(N)$ & $117$ & $3$ & $39$ & $39$ & $3$\\
 & $\Gamma_1(N)$ & $351$ & $9$ & $39$ & $39$ & $3$\\
 & $\Gamma(N)$ & $110\,539\,728$ & $2\,834\,352$ & $39$ & $39$ & $3$\\
\bottomrule
\end{tabular}
\end{center}

\begin{example}[A volcano of height one]\label{ex:heightone}
\normalfont
Let $q=2$, $k=\F_8$, $L=T+1$ and $N=T^2+T+1$. Set
$\phi_T=u^2+u$. Identifying $T$ with $\phi_T$, we have
\[
 \begin{aligned}
 \pi&=u^3=T+(T+1)u\\
 \mathcal O&=\F_2[u]=A\oplus Au\\
 R&=A[\pi]=A+L\mathcal O.
 \end{aligned}
\]
Indeed $u=(\pi-T)/L$ is integral over $A$ and $\F_2[u]$ is
integrally closed. Since $u$ is an endomorphism of $\phi$,
we have $\End_k(\phi)=\mathcal O$. The prime $L=u^2+u+1$
is inert in $E$ and the conductor of $R$ is $L\mathcal O$.
Thus the height is one and there are no horizontal edges.

Since $\mathcal O$ is principal, every fractional
$\mathcal O$-ideal represents the same vertex $v$. Here the
order is maximal away from $L$, so $v$ is the unique crater
vertex. The three lines in $\mathcal O/L\mathcal O$
are stable under $\pi$, as $\pi\equiv T\pmod{L\mathcal O}$.
By Lemma~\ref{lem:edges} they give three distinct lattices
between $\mathcal O$ and $L^{-1}\mathcal O$. These lattices
generate the same fractional $\mathcal O$-ideal
$L^{-1}\mathcal O$ since $L$ is inert. Any scalar identifying
two of them must therefore lie in $\mathcal O^\times=\{1\}$.
Hence the three floor vertices are distinct. Each has a
unique ascending edge, given by the dual isogeny.

At $v$ we have $B=\F_4$ and
\[
 \phi[N]\simeq\mathcal O/N\mathcal O
 =\F_2[u]/(u^4+u+1)\simeq\F_{16}.
\]
The polynomial $u^4+u+1$ has no root in $\F_2$ and its
remainder modulo $u^2+u+1$ is $1$. Thus it is irreducible. The class of $u$ has order
$15$, since neither $u^3$ nor $u^5=u^2+u$ is equal to $1$.
There are $15/3=5$ lines, $15$ nonzero points and
$(16-1)(16-4)=180$ ordered bases. The same counts hold at
each floor vertex, since all four automorphism groups are
trivial. Multiplication by four gives the total number of
vertices at each level.

Following an isogeny from $v$ by its dual sends a marking
$s$ to $Ls$. The class of $L$ generates $B^\times$ since $L\not\equiv1\pmod N$
and $\#B^\times=3$. Consequently the least positive integer $d$ for which
$L^ds=s$ is $1$ for a line and $3$ for a point or a basis.
Every return to $v$ is a succession of such pairs of edges.
Thus each component contains $d$ crater vertices and $3d$
floor vertices. Its closed paths have lengths divisible by
$2d$ and there is one of length $2d$, so the period is $2d$. Dividing the number
of markings at $v$ by $d$ gives the first three component
counts in the table. Frobenius acts by $u^3$, which has
order five even modulo $B^\times$. Its orbits on the
vertices and on the components therefore have length five.

In Figure~\ref{fig:levels}, $v_i$ denotes the vertex above
$v$ with marking $L^is$. The indices are taken modulo three.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=.92,>=Stealth,
  centre/.style={circle,draw=black,fill=black,inner sep=2.25pt},
  leaf/.style={circle,draw=black,fill=white,inner sep=2pt},
  route/.style={line width=.52pt}]
\node[centre,label=above:{$v$}] (v) at (-3.25,1.2) {};
\foreach \a/\i in {-4.65/1,-3.25/2,-1.85/3}{
\node[leaf,label=below:{$w_{\i}$}] (w\i) at (\a,-.9) {};
\draw[route,<->] (v) -- (w\i);}
\node[centre,label=above:{$v_0$}] (a) at (2.5,1.72) {};
\node[centre,label=below left:{$v_1$}] (b) at (.64,-.94) {};
\node[centre,label=below right:{$v_2$}] (c) at (4.36,-.94) {};
\foreach \s/\t in {a/b,b/c,c/a}{
\foreach \d in {-.54,0,.54}{
\path (\s) -- coordinate[midway] (md) (\t);
\node[leaf] (w) at ($(md)!\d cm!90:(\t)$) {};
\draw[route,->] (\s) -- (w);
\draw[route,->] (w) -- (\t);}}
\node at (-3.25,-2.06) {$\Gamma_0(N)$};
\node at (2.5,-2.06) {$\Gamma_1(N)$ or $\Gamma(N)$};
\end{tikzpicture}
\caption{A component in Example~\ref{ex:heightone}. The filled vertices lie
on the crater. A path of length two from the crater ends
at $v$ on the left and carries $v_i$ to $v_{i+1}$ on the right.}
\label{fig:levels}
\end{figure}

\end{example}

\begin{example}[Three rational kernels in rank three]\label{ex:threekernels}
\normalfont
Let $k=\F_q$ with $q=5$, $L=T-1$ and $N=T-3$. Set
$\phi_T=f(u):=u^3-u^2+u$. In this case $\pi=u$ and
$R=\F_5[u]$. Since $R$ is principal, there is only one
unmarked vertex. We have
\[
 L=f(u)-1=(u-1)(u-2)(u-3).
\]
Thus $R/LR$ is a product of three copies of $\F_5$ on which
$u$ acts with distinct eigenvalues $1$, $2$ and $3$.
The three eigenspaces give the kernels of the endomorphisms
$u-i$ for $1\leq i\leq3$. Each edge is therefore a loop
on the unmarked graph.

Since $f(u)-3$ has no root in $\F_5$, it is irreducible
and $R/NR\simeq\F_{125}$. The automorphism group is
$R^\times=\F_5^\times=B^\times$. Hence both the lines
and the isomorphism classes of marked points are identified
with the group
\[
 C:=\F_{125}^\times/\F_5^\times
\]
of prime order $31$. The class of $u$ is nontrivial and
therefore generates $C$. In $\F_{125}$, using
$u^3=u^2-u+3$, we obtain
\[
 \begin{aligned}
 u-1&=3u^4\\
 u-2&=4u^{21}\\
 u-3&=2u^6.
 \end{aligned}
\]
Labelling the class of $u^j$ by $j\in\Z/31\Z$, we see that
the three edges add $4$, $21$ and $6$, respectively, and
Frobenius adds $1$. Each step by itself gives a cycle
of length $31$. Taking the three steps in succession gives
a closed walk of length three since $4+21+6=31$. It follows
that the graph is connected and its period is one.

The action of $C$ on ordered bases modulo $\F_5^\times$
is free, since a multiplier fixing the class of the first
vector already belongs to $\F_5^\times$. On each orbit,
taking the first vector induces an isomorphism with the
point graph. Thus there are
\[
 \frac{\#\GL_3(\F_5)}{4\cdot31}
 =\frac{(125-1)(125-5)(125-25)}{124}=12\,000
\]
components at full level. Frobenius preserves each component
and acts transitively on its vertices.

\end{example}

\begin{example}[A repeated prime in the level]\label{ex:repeatedprime}
\normalfont
Let $k=\F_q$ with $q=3$, $L=T-1$ and $N=(T+1)^2$. Again set
$\phi_T=f(u):=u^3-u^2+u$. We have $\pi=u$, $R=\F_3[u]$ and
\[
 L=f(u)-1=(u-1)(u^2+1).
\]
Since $u^2+1$ is irreducible, there is only one rational
kernel. Thus the unmarked graph has a single vertex with
one loop, given by $\alpha:=u-1$.

Set $\delta:=f(u)+1$. This cubic has no root in $\F_3$.
Consequently the ring $D_N:=\F_3[u]/(\delta^2)$ has residue
field $\F_{27}$ and $B$ is identified with the subring
$\F_3+\delta\F_3$ of $D_N$. Under the identification
$\phi[N]\simeq D_N$, a point has exact order $N$
if and only if it is a unit, since the nonunits are precisely
the elements killed by $\delta$. There are $27^2-27=702$
units. For lines one divides by $\#B^\times=6$ and for
points by $\#R^\times=2$. Each ordered basis modulo $\delta$
has $3^9$ lifts to a basis over $B$, since one can lift
the nine matrix entries independently. Dividing by the two scalar automorphisms gives
\[
 \frac{3^9\#\GL_3(\F_3)}{2}
 =\frac{3^9(27-1)(27-3)(27-9)}{2}
 =110\,539\,728
\]
vertices at full level.

Let $C=B^\times$ for lines and $C=\F_3^\times$ for points
and bases. The group $D_N^\times/C$ acts freely on the
corresponding vertices. Indeed a generator of a line, a
point of exact order $N$ and the first vector of a basis
are all units. The components are the cycles of $\alpha$
and Frobenius acts by $u$. The length of a Frobenius orbit
on vertices is therefore the order of $u$ in $D_N^\times/C$.
A power of Frobenius preserves a component precisely when
the corresponding power of $u$ belongs to $\langle\alpha\rangle$.
Thus the length of a Frobenius orbit on components is the
index of $\langle\alpha\rangle$ in $\langle u,\alpha\rangle$.

Modulo $\delta$, neither $u$ nor $\alpha$ belongs to
$\F_3$. Hence both generate $\F_{27}^\times/\F_3^\times$,
which has prime order $13$. In $D_N$,
reduction using $u^3=u^2-u-1+\delta$ gives
\begin{equation}\label{eq:examplepowers}
 \begin{aligned}
 -u^{13}&=1-\delta(1+u)\\
 \alpha^{13}&=1+\delta(u^2-u-1).
 \end{aligned}
\end{equation}
Since $\delta^2=0$, multiplication in $1+\delta D_N$
corresponds to addition in $\F_{27}$. Passing to the
quotient by $B^\times$ further identifies coefficients
which differ by an element of $\F_3$. The two coefficients
in \eqref{eq:examplepowers} are independent even in the
additive quotient $\F_{27}/\F_3$, as is seen by comparing
the coefficients of $u$ and $u^2$. Consequently both thirteenth powers have order three and
generate a group of order nine. This is the entire kernel
of reduction on $\langle u,\alpha\rangle$. Indeed, the
kernel has exponent three and raising to the thirteenth
power fixes it, whereas every thirteenth power reduces to
the identity. Thus $u$ and $\alpha$ each have order $39$
and $\#\langle u,\alpha\rangle=13\cdot3^2$. It follows that each component is a
cycle of length $39$ and the Frobenius orbits on components
have length $13\cdot3^2/39=3$. Dividing the vertex counts
by $39$ gives the component counts in the table.

\end{example}

\begin{example}[Extra automorphisms on the crater]\label{ex:extraautomorphisms}
\normalfont
Let $q=2$, $k=\F_{64}$ and let $\omega\in k$ satisfy
$\omega^2+\omega+1=0$. Set $\phi_T=\omega+\tau^2$,
$L=T$ and $N=T^4+T+1$. Then $P=T^2+T+1$ and
$\phi_P=\tau^2+\tau^4$, so $\phi$ is ordinary. Since
$\omega$ commutes with $\tau^2$, we have
\[
 \pi=\tau^6=(T+\omega)^3=T^3+T+1+(T^2+T)\omega.
\]
It follows that $E=\F_4(T)$ and $R=A+(T^2+T)\mathcal O$,
where $\mathcal O=\F_4[T]$. Moreover $\End_k(\phi)=\mathcal O$,
since $T$ and $\omega$ are endomorphisms. The conductor of
$R$ is $(T^2+T)\mathcal O$. Indeed, for $a,b\in A$, both
$a+b\omega$ and $\omega(a+b\omega)$ belong to $R$ precisely
when $T^2+T$ divides both $a$ and $b$.

Consider the component containing $\phi$. The prime $T$
is inert in $\F_4[T]$. The height is $v_T(T^2+T)=1$. As in Example~\ref{ex:heightone}, there is
one unmarked crater vertex and there are three descending
kernels. This time $H:=\Aut_k(\phi)=\F_4^\times$ acts
transitively on the kernels, since $\phi[T]$ is one
dimensional over $\F_4$. Hence the three edges have the
same terminus. The unique floor vertex has endomorphism
ring $A+T\mathcal O$, since only the order at $T$ changes.
Its automorphism group is trivial.

The polynomial $N$ is irreducible over $\F_2$. Set
$t:=T\bmod N$ in $B=\F_{16}$. As in Example~\ref{ex:heightone}, $t$ has
order $15$. Since the roots of $X^2+X+1$ in $B$ are
$t^5$ and $t^{10}$, we may identify
\[
 \phi[N]\simeq\mathcal O/N\mathcal O\simeq B\times B
\]
so that $\omega$ acts by $(x,y)\mapsto(t^5x,t^{10}y)$.
Multiplication by $T$ acts by the common scalar $t$.

We count the marked vertices above the crater and the
floor separately. In Theorem~\ref{thm:main} we have
$U_D=\mathcal O[1/T]^\times=H\langle T\rangle$. Thus
the component of $s$ corresponds to the orbit
$\Omega:=H\langle t\rangle s$. Fix an ascending isogeny
to identify the torsion at the floor with that at the
crater. The floor vertices in this component correspond
to the elements of $\Omega$, since the automorphism group
at the floor is trivial. The crater vertices correspond
to the $H$-orbits in $\Omega$. Set
\[
 d:=\min\{j\geq1\mid t^js\in Hs\}.
\]
Then $\Omega$ is the disjoint union of the $d$ orbits
$Ht^js$ for $0\leq j<d$. Thus the component contains
$d$ crater vertices and $d\cdot\#(Hs)$ floor vertices.
As in Example~\ref{ex:heightone}, a path of length two from the crater
sends $Hs$ to $Hts$, so the period is $2d$.

For $\Gamma_0(N)$ we have $d=1$. Of the $17$ lines in
$B^2$, the two coordinate axes are fixed by $H$. On the
remaining lines, the ratio $x/y$ is multiplied by $t^{-5}$
under $\omega$, giving five orbits of size three. Hence
there are two components of size two and five of size
four, giving $24$ vertices in all. Frobenius multiplies
$x/y$ by
\[
 \left(\frac{t+t^5}{t+t^{10}}\right)^3
 =\left(\frac{t^2}{t^8}\right)^3=t^{-18}.
\]
This element has order five modulo $\langle t^5\rangle$.
Thus Frobenius fixes the two smaller components pointwise
and permutes the other five transitively.

For $\Gamma_1(N)$ every nonzero point has an $H$-orbit
of size three. On either axis the action of $H$ is by the
scalars $\langle t^5\rangle$, so $d=5$. The $15$ nonzero
points on each axis form one orbit under $H\langle t\rangle$.
This gives two components of size $5+15=20$ and period
$10$. If $xy\ne0$, the equality
$t^j(x,y)=(t^{5i}x,t^{10i}y)$ implies $t^{5i}=t^{10i}$
and hence $t^j=1$. Thus $d=15$. The $15^2$ such points
give $15^2/45=5$ components of size $15+45=60$ and
period $30$.

Finally, an element of $H$ acting as a common scalar on
a basis is the identity. Thus $d=15$ and $\#(Hs)=3$ at
full level. The number of components is
\[
 \frac{\#\GL_2(\F_{16})}{45}
 =\frac{(256-1)(256-16)}{45}=1360.
\]
Each has $60$ vertices and period $30$.
\end{example}

\begingroup
\raggedright
\bibliographystyle{alpha}
\bibliography{references}
\endgroup
\end{document}